\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{longtable}

\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Counting Minimal Forts via Visibility and Random Stalled Sets},pdfauthor={Thibault Mansuy}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\M}{\mathcal M}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\e}{\mathrm e}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\pb}{\bar p}
\newcommand{\dd}{\delta_c}
\allowdisplaybreaks
\title{\vspace{-1.2em}\bfseries Counting Minimal Forts via Visibility\\and Random Stalled Sets}
\author{Thibault Mansuy}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A fort in a finite simple graph is a nonempty vertex set such that no outside vertex has exactly one neighbor in the set. Cameron and Li conjectured that every graph on $n$ vertices has at least $n/3$ inclusion-minimal forts. We prove this bound for graphs without a $K_4$ minor. The proof uses a finite computation and is formalized in Lean, with compiled evaluation of the certificate. For vertex-transitive graphs we prove the strict inequality $3m>n$ in degree at least seven, where $m$ counts the minimal forts. For each fixed treewidth bound, we give a decision algorithm for the conjecture and prove a linear lower bound on the number of minimal forts. A larger computation extends the first result to graphs without a $W_4$ minor, where $W_4$ is the wheel with four spokes. This extension is not formalized, and one part of the computation has no independent implementation. For general graphs we show that $n+Z\le 6\lambda^2-2\lambda$, where $Z$ is the zero forcing number and $\lambda$ is the maximum length of a sequence of minimal forts in which each fort covers a new vertex. Sampling stalled sets also yields exponential lower bounds with high probability for uniformly random simple graphs with prescribed degrees between three and a fixed constant. The unrestricted conjecture remains open in this work.
\end{abstract}


\smallskip
\section{Introduction}

Let $G$ be a finite simple undirected graph. A nonempty set $F\subseteq V(G)$ is a \emph{fort} if $|N(v)\cap F|\ne 1$ for every $v\notin F$. Minimality always means inclusion-minimality. Write $\M(G)$ for the minimal forts, $m(G)=|\M(G)|$ and $n(G)=|V(G)|$. We omit the argument when the graph is understood. Neighborhoods are open unless written with square brackets. For a set $S$, $N[S]$ includes $S$ and every vertex adjacent to $S$.

Becker et al.~\cite{becker} studied the enumeration of minimal forts, including explicit formulas for paths and cycles. Cameron and Li~\cite{cl} proved the lower bound $m\ge n/3$ for trees and conjectured it for all graphs. Their acknowledgments credit Joseph Previte with suggesting this bound. In the first version, Cameron and Li~\cite[Section 6]{cl1} report a computational check through order ten and state the Eulerian case as Theorem 6.2. The Eulerian statement is absent from version 3~\cite{cl}. We do not use it. Abiad and Ghasemi Nezhad~\cite{ag} obtained the bound for block graphs and studied exponential growth of the number of forts in several classes. Counting only minimal forts poses an additional problem, since many different forts can have the same minimal subfort.

Our main result on the conjecture itself concerns a class of graphs of unbounded size. By Theorem~\ref{th:tw}, every graph without a $K_4$ minor satisfies $n\le3m$. In particular, this recovers the bound for trees. The proof is computer-assisted, and its Lean formalization uses compiled evaluation for the finite check. Theorem~\ref{th:w4} extends it to graphs without a $W_4$ minor, where the finite computation has not been verified formally and one part of it has no independent implementation (see the end of Section~\ref{sec:w4}). No theorem outside Section~\ref{sec:w4} depends on it. Section~\ref{sec:repl} treats the underlying method in general. It shows that under a finite set of tests, parts with bounded boundary admit replacements of bounded size (Theorem~\ref{th:repl}), and that the conjecture is decidable for every bounded treewidth (Theorem~\ref{th:decide}).

For general graphs we use two methods. First, we show that vertices outside the union of the minimal forts can be ordered by unique adjacency to vertices in that union. We use this ordering to bound the number of vertices covered by a sequence of minimal forts. For $n>0$ we obtain
\begin{equation}\label{eq:universal}
 m\ \ge\ \lambda\ \ge\ \frac{1+\sqrt{1+6(n+Z)}}6
\end{equation}
where $\lambda$ is the Grundy covering number of the hypergraph of minimal forts on their union. We also study vertex deletion, give an exact formula at a cut vertex and show how to shorten paths in a smallest counterexample. Second, we sample blue sets on which zero forcing stops immediately. We use the resulting inequalities to study girth, symmetry, prescribed degrees and distance. In Section~\ref{sec:trans} we instead choose one vertex from every minimal fort. This proves the conjecture for all vertex-transitive graphs of degree at least seven, without a condition on the girth (Corollary~\ref{cor:vt} and Theorem~\ref{th:seven}).

Between these two parts, Sections~\ref{sec:cores}--\ref{sec:repl} study the conjecture by reductions. We show that a smallest counterexample to $n\le3m$ consists of a 2-connected graph and at most one leaf at each vertex, where the vertices carrying leaves lie in no minimal fort (Theorem~\ref{core}). We prove $n\le3m$ if the minimal forts are pairwise disjoint (Theorem~\ref{disjoint}), and for all graphs with at most twelve vertices (Corollary~\ref{twelve}). These proofs work in a larger class of graphs, with edges of weight one and two, which is closed under a contraction. Theorem~\ref{four} and Corollary~\ref{fifteen} extend the range to fifteen vertices, Theorem~\ref{th:tw} treats all graphs without a $K_4$ minor, and Theorem~\ref{th:w4} all graphs without a $W_4$ minor. These four results are computer-assisted. Section~\ref{sec:obst} gives examples in which no single vertex deletion lowers $m$. The other main arguments do not require searches. The examples in Section~\ref{sec:obst} are checked by finite enumeration.

\subsection*{Zero forcing facts}
Starting with a set of blue seeds and all other vertices white, a blue vertex can force its only white neighbor to turn blue. A winning set is one from which all vertices can turn blue. Its minimum possible size is $Z=Z(G)$. A winning set must meet every fort, since the first force entering a missed fort would contradict the outside test. Conversely, if forcing stops with any white vertices, they form a fort, which contains a minimal fort. Hence meeting every minimal fort suffices. Choosing one vertex from each minimal fort gives $Z\le m$~\cite[Proposition 5.1]{cl1}.

Every vertex acts as a source at most once. If a winning process uses the forces $u_i\to v_i$ in increasing order of $i$, the vertices which never act form a winning set of the same size. Indeed, perform $v_i\to u_i$ in decreasing order. At this step the white vertices are the original sources through index $i$. The vertex $v_i$ is blue since it could act only after receiving its color. No earlier source could have been adjacent to $v_i$, then a later white target. This proves reversal.

\section{Vertices outside the minimal forts}\label{sec:visible}

Put $T=\bigcup_{F\in\M}F$ and $I=V(G)\setminus T$. Call the vertices in $T$ visible. The vertices in $I$ are the fort-irrelevant vertices studied by Jacob~\cite{jacob}, who showed their equivalence to vertices occurring in no minimal zero forcing set. See also Grood et al.~\cite{grood} for irrelevance in zero forcing.

The following lemma adapts the argument of Abiad and Ghasemi Nezhad~\cite[Lemma~2.3]{ag}, who delay the use of a specified vertex as a forcing source and then reverse the forcing chains. We use this idea with nonnegative integer edge weights at an auxiliary vertex and allow disconnected graphs.

\begin{lemma}[Auxiliary vertex]\label{lem:weight}
Let $D$ be a graph and give its vertices nonnegative integer weights $p_v$. If no minimal fort of $D$ has total weight one, there is a subset $U$ containing no fort of $D$ such that
\[
 |N_D(v)\cap U|+p_v\ne1 \qquad(v\in V(D)\setminus U).
\]
The empty set is allowed.
\end{lemma}
\begin{proof}
Adjoin a vertex $z$ with edge weight $p_v$ to $v$, omitting zero-weight edges. Old edges have weight one. In this auxiliary graph a force requires total edge weight one into the white vertices, and the fort condition uses the same weighted test. The hitting criterion and reversal still hold. Each forcing edge has weight one and all remaining edges into white vertices have weight zero.

Each minimal fort of $D$ is still a fort. Take minimum winning seeds in the auxiliary graph and play to exhaustion without letting $z$ act. If white vertices remain, $z$ must be blue, since otherwise no force would be possible even without the restriction. The white vertices would then form a fort of $D$, containing an old minimal fort missed by the seeds. This is impossible. By reversal there are minimum winning seeds including $z$. Removing $z$ loses, so some minimal fort $J$ meets these seeds only at $z$. The set $U=J\setminus\{z\}$ contains no fort of $D$, since a minimal such fort would be a proper subfort of $J$. Its outside tests are the asserted inequalities.
\end{proof}

\begin{theorem}[Unique adjacency]\label{th:visible}
For every nonempty $Q\subseteq I$ there exists $t\in T$ with $|N(t)\cap Q|=1$.
\end{theorem}
\begin{proof}
Suppose no such $t$ exists. Reserve the set $R_0=I\cap N[Q]$ and let $D_0=G-R_0$. Every vertex of $D_0$ has either zero or at least two neighbors in $Q$. This holds by assumption for visible vertices and by the definition of $R_0$ for the others.

At step $j$, if there is a minimal fort $K_j$ of $D_{j-1}$ with exactly one edge to $R_{j-1}$, let $r_j$ be the endpoint of that edge in $R_{j-1}$. Put
\[
 R_j=R_{j-1}\setminus\{r_j\},\qquad
 D_j=D_{j-1}-N_{D_{j-1}}[K_j].
\]
The vertex $r_j$ cannot belong to $Q$, since the other endpoint would then see exactly one member of $Q$. Thus $Q$ stays reserved. Stop after $s$ steps when there is no such fort. The procedure terminates, possibly with $s=0$.

Apply Lemma~\ref{lem:weight} to $D_s$ with $p_v=|N_G(v)\cap R_s|$, obtaining $U$. We claim that
\[
 H=R_s\cup U\cup\bigcup_{j=1}^s K_j
\]
is a fort. It contains $Q$. Each omitted $r_j$ sees $K_j$ and a member of $Q$ by the choice of $R_0$. A vertex removed as a neighbor of $K_j$ outside $K_j$ sees at least two members of that fort. The remaining outside vertices lie in $D_s\setminus U$, have no neighbors in the earlier $K_j$, and pass by the lemma.

Take a minimal fort $J\subseteq H$. It avoids all of $R_0$ since $R_0\subseteq I$. Its intersection with $U$ must be empty, as a nonempty intersection would be a fort of $D_s$ by the absence of edges from $D_s$ to the earlier $K_j$. Now let $j$ be the last index with $J\cap K_j\ne\varnothing$. The graph $D_{j-1}$ has no edges to earlier selected sets, so $J\cap K_j$ is a fort there. By minimality it equals $K_j$. For each $i<j$, the vertex $r_j$ still belonged to $R_{i-1}$ when $K_i$ was chosen. The only vertex in $R_{i-1}$ adjacent to $K_i$ was $r_i\ne r_j$. Thus $r_j$ sees exactly one member of $K_j$ and none of the earlier sets. This contradicts the fort test for $J$.
\end{proof}

\begin{corollary}\label{cor:size}
We have $|I|\le |T|-Z$, and every vertex in $I$ has at least two neighbors in $T$.
\end{corollary}
\begin{proof}
Starting with $Q=I$, repeatedly choose $t_i\in T$ having a unique neighbor $v_i$ in the remaining set and remove $v_i$. The $t_i$ are distinct. With $I$ initially blue and all of $T$ except the $t_i$ blue, execute $v_i\to t_i$ in reverse order. For $j<i$, $t_j$ had no edge to $v_i$ because $v_i$ was still in the remaining set at step $j$. Thus all forces work. Since seeds in $I$ hit no minimal fort, they may all be removed, giving $Z\le |T|-|I|$.

Apply Theorem~\ref{th:visible} to a singleton in $I$. A visible neighbor belongs to some minimal fort, which the given vertex must meet in at least two neighbors.
\end{proof}

\begin{proposition}\label{prop:size}
If $F$ is a minimal fort and $p$ vertices outside $F$ meet every other minimal fort, then $|F|\le3p+2$.
\end{proposition}
\begin{proof}
Start with the $p$ vertices blue and exhaust all forces. Write $W$ for the remaining white set. It contains $F$ and no other minimal fort. There are at most $p$ blue vertices with neighbors in $W$, since each force consumes one unused source and creates one blue vertex. Among them let $s$ have exactly two white neighbors. Mark both white neighbors of each such vertex. At most $2s$ members of $F$ are marked.

We may assume $|W|>1$ and that some member of $F$ is unmarked. Any unmarked $v\in F$ wins when added to the current blue set. No old blue vertex can then make the first move, so $v$ must have degree one in $G[W]$. This holds for every unmarked member of $F$.

Complete the process after adding one such vertex $v_0$. At most $p-s$ other unmarked members of $F$ are forced by old blue vertices, since both white neighbors of each of the $s$ excluded sources were marked. Every remaining unmarked member of $F$ is forced from inside $W$ and cannot act afterwards, since its only neighbor in $W$ is now blue. There are at most $p+1$ terminal vertices in $W$, by following the forcing chains starting at $v_0$ and at vertices forced into $W$ by old blue sources. Thus
\[
 |F|\le 2s+1+(p-s)+(p+1)=2p+s+2\le3p+2.\qedhere
\]
\end{proof}

\subsection*{Covering the visible vertices}

Let $\lambda=\lambda(G)$ be the largest length of a sequence of minimal forts, each containing a vertex outside the union of its predecessors. A longest sequence covers $T$, since otherwise a fort meeting an uncovered vertex could be appended. Thus $\lambda$ is the Grundy covering number of $(T,\M)$ in the terminology of Bre\v{s}ar, Henning and Rall~\cite[Section 8]{grundy}. We set $\lambda=0$ for the empty graph.

Equivalently, one can pick vertices $w_1,\ldots,w_k$ with witnesses $F_i\in\M$ such that $w_i\in F_i$ and $F_i$ avoids all earlier picks. Reversing the witnesses gives the sequence of forts above. Conversely, choose a newly covered vertex at each step of such a sequence and reverse these choices.

\begin{theorem}\label{th:rank}
For every finite simple graph,
\[
 Z\le\lambda\le m,\qquad |F|\le3\lambda-1\quad(F\in\M),\qquad
 n+Z\le6\lambda^2-2\lambda .
\]
\end{theorem}
\begin{proof}
The witnesses are distinct. A longest sequence of picks meets every minimal fort, since a missed fort would supply another pick. This proves the first inequalities.

Fix $F\in\M$. While a different minimal fort $J$ avoids all previous picks, choose a vertex of $J\setminus F$, which exists by minimality. The picks are distinct, so the procedure terminates. The resulting $p$ vertices meet every other minimal fort. Any vertex of $F$ extends the sequence, so $p\le\lambda-1$. Proposition~\ref{prop:size} gives $|F|\le3p+2\le3\lambda-1$.

A longest sequence of forts covers $T$. By Corollary~\ref{cor:size},
\[
 n+Z\le2|T|\le 2\lambda(3\lambda-1).
\]
For $n>0$ we have $\lambda\ge1$, so completing the square gives \eqref{eq:universal}.
\end{proof}

For example, the minimal forts of a star with $r\ge2$ leaves are the leaf pairs. Thus $m=\binom r2$ while $\lambda=r-1$, attained by listing the pairs through a fixed leaf. The first pair covers two leaves and each further pair must cover at least one more.

The coefficient of $p$ in Proposition~\ref{prop:size} cannot be decreased while keeping an absolute additive constant. For $p\ge2$ take vertices $x_i,h_i,a_i,b_i$ indexed modulo $p$ and edges $x_ih_i,h_ia_i,x_ib_i,b_ih_{i+1}$. The set $F$ of all vertices except the $b_i$ is a fort. In any fort contained in $F$, membership of $h_i$ forces membership of $x_i,a_i$ by their outside tests. In the absence of $h_i$, the test at $h_i$ makes $x_i,a_i$ agree. Thus any occupied block contains $x_i$, whence the test at $b_i$ forces $h_{i+1}$. Continuing around the cycle gives all of $F$. Consequently $F$ is minimal, has size $3p$, and the $p$ omitted vertices meet every other minimal fort.

\subsection*{How sharp can a linear bound be?}

The bound $n+Z\le6\lambda^2-2\lambda$ is quadratic, and we do not know a linear one. We record a reformulation and an example. Fix a longest sequence $K_1,\ldots,K_\lambda$ as in the definition of $\lambda$ and put $N_i=K_i\setminus(K_1\cup\cdots\cup K_{i-1})$.

\begin{lemma}\label{lem:trans}
The sets $N_1,\ldots,N_\lambda$ partition $T$, and every set containing one vertex of each $N_i$ is winning.
\end{lemma}
\begin{proof}
A longest sequence covers $T$, which gives the partition. Let $v_i\in N_i$ for all $i$, and suppose that a minimal fort $J$ avoids all $v_i$. Then $J,K_1,\ldots,K_\lambda$ is a longer sequence, since $v_i\in K_i$ lies neither in $J$ nor in $K_1,\ldots,K_{i-1}$, a contradiction.
\end{proof}

Since $n\le2|T|$, a bound $n\le C\lambda$ for all graphs is equivalent to a bound on the average size of the classes $N_i$. The constant cannot be less than three, even for 2-connected graphs. For $c\ge3$ let $R_c$ have the vertices $x_i,t_i,b_i$ for $i$ modulo $c$, where $t_i$ and $b_i$ are both adjacent to exactly $x_i$ and $x_{i+1}$.

\begin{proposition}\label{prop:ring}
The graph $R_c$ is 2-connected, $n=3c$, $\lambda=c+2$ and $m=2^c+c+1$.
\end{proposition}
\begin{proof}
Let $P_i=\{t_i,b_i\}$ and $M=\{x_1,\ldots,x_c\}$. Each $P_i$ is a minimal fort. Let $F$ be a minimal fort that contains no $P_i$. For each $i$ some vertex of $P_i$ is outside $F$, so its test shows that $x_i$ and $x_{i+1}$ are both in $F$ or both outside. Hence $M\subseteq F$ or $M\cap F=\varnothing$. As $M$ is a fort, the first case gives $F=M$. In the second case $x_i$ sees one vertex for each of $P_{i-1},P_i$ that meets $F$. So $F$ meets both or none of them, and $F$ contains exactly one vertex of each $P_i$. All $2^c$ such sets are minimal forts. This gives $m$.

For 2-connectedness, delete a vertex. If it is some $t_i$ or $b_i$, the remaining vertices of $M$ still lie on a cycle through one remaining vertex of each $P_j$, and every other vertex is adjacent to $M$. If it is $x_i$, then $x_{i+1},t_{i+1},x_{i+2},\ldots,t_{i-2},x_{i-1}$ is a path containing $M\setminus\{x_i\}$, and every other vertex is adjacent to one of its vertices since $c\ge3$.

Consider picks $w_1,w_2,\ldots$ with witnesses. At most one pick has witness $M$. Suppose that a pick is the second one in some $P_i$. Its witness is neither $P_i$ nor $M$, so it is one of the $2^c$ transversals. Afterwards both vertices of $P_i$ are picked, and every transversal contains a pick. So the later witnesses are sets $P_j$ without picks or $M$, and there is no further second pick. Hence $\lambda\le c+2$. Conversely, pick $t_1,\ldots,t_c$ with witnesses $P_i$, then $b_1$ with witness $\{b_1,\ldots,b_c\}$, then $x_1$ with witness $M$.
\end{proof}

\subsection*{Deleting a vertex}

For a vertex $v$, put $D=G-v$ and define
\[
 \mathcal B_v=\{K\in\M(D):|K\cap N_G(v)|=1\}.
\]
We call the members of $\mathcal B_v$ the \emph{spoilers} of $v$. For $K\in\mathcal B_v$ call the unique member of this intersection its \emph{contact}. Every other minimal fort of $D$ stays minimal in $G$. It passes the extra test at $v$, and any subfort in $G$ would also be a fort of $D$.

\begin{theorem}\label{th:del}
If $v\in I$, then $Z(G-v)=Z(G)+1$. Whenever $Z(G-v)>Z(G)$, two members of $\mathcal B_v$ have different contacts.
\end{theorem}
\begin{proof}
Recall the vertex spread bound~\cite{spread}. Given a winning set $S$ of $G$, remove $v$ from $S$ and add the target of $v$ if it acts. The result wins $D$ by following the original forces, skipping those incident with $v$ and any whose target is already blue. Thus $Z(D)\le Z(G)+1$, and $Z(D)\le Z(G)$ if a minimum winning set contains $v$.

Suppose $v\in I$ and some winning set $S$ of $D$ has size at most $Z(G)$. Every minimal fort of $G$ avoids $v$ and is a fort of $D$, so $S$ wins $G$ and has size $Z(G)$. Run a winning process in $G$ until $v$ turns blue. Now finish using only forces in $D$, which is possible since the blue vertices there include $S$. The vertex $v$ never acts. By reversal it belongs to a minimum winning set. Removing it still leaves a set meeting every minimal fort of $G$, a contradiction.

Now assume $Z(D)>Z(G)$. In a minimum forcing process neither the initial set $S$ nor its reversal contains $v$. Thus the process includes $u\to v$ and $v\to w$ with $u\ne w$. Since $|S|<Z(D)$, some $K\in\M(D)$ misses $S$. The first force entering $K$ has a source outside $K$ with exactly one neighbor in $K$, necessarily $v$ by the fort test in $D$. Hence $K$ has contact $w$. Reversing the process gives another such fort with contact $u$.
\end{proof}

\begin{corollary}\label{cor:deletion}
In a smallest counterexample to $n\le3m$, every $\mathcal B_v$ is nonempty. If $|\mathcal B_v|=1$, then $n=3m(G)+1$ and $m(G-v)=m(G)$.
\end{corollary}
\begin{proof}
If $|\mathcal B_v|\le1$, Theorem~\ref{th:del} implies that $v$ is visible. Counting the surviving forts and one containing $v$ gives $m(G)\ge m(G-v)-|\mathcal B_v|+1$. Hence
$n-1\le3m(G-v)\le3m(G)\le n-1$.
Equality forces $|\mathcal B_v|=1$.
\end{proof}

\section{Paths, forests and cut vertices}\label{sec:paths}

\begin{proposition}\label{pr:degree2}
Let $v\in I$ and $D=G-N[v]$. If $K\in\M(D)$ fails to be a minimal fort of $G$, then one neighbor of $v$ has exactly one neighbor in $K$ and at least two other neighbors of $v$ have none. At degree two all survive and $m(G)\ge m(D)+1$.
\end{proposition}
\begin{proof}
If $K$ passed all tests at $N(v)$, it would stay minimal by restriction to $D$. Thus some $y\in N(v)$ sees exactly one member of $K$. If every neighbor of $v$ sees $K$, then $K\cup\{v\}$ is a fort. A minimal subfort omits $v$ and must equal $K$ by restriction to $D$, contradicting the test at $y$.

Suppose exactly one neighbor $x$ misses $K$. Put $E=D-N_D[K]$. If some $L\in\M(E)$ contains exactly one neighbor of $x$, take $H=K\cup L\cup\{v\}$. Otherwise apply Lemma~\ref{lem:weight} on $E$ with weights indicating adjacency to $x$, obtaining $U$, and take $H=K\cup U\cup\{x,v\}$.

In both cases $H$ is a fort. Neighbors of $v$ other than $x$ see both $v$ and a member of $K$. The vertex $x$ either sees $v$ and a member of $L$ or belongs to $H$. Vertices of $N_D[K]\setminus K$ see at least two members of $K$, and the tests in $E$ hold by construction. A minimal subfort $J$ omits $v$, hence also $x$ by the test at $v$. A nonempty intersection with $E$ would be a fort of $E$. In the first case it would equal $L$ and violate the test at $x$. In the second it would be contained in $U$, which is impossible. Thus $J\subseteq K$, again a contradiction.

At degree two all minimal forts of $D$ therefore survive. Corollary~\ref{cor:size} gives an additional minimal fort meeting $N(v)$.
\end{proof}

\subsection*{A recurrence with an arbitrary exterior}

Adjoin distinct $x,y$ to a graph $D$ with neighbor sets $X,Y$ in $D$. A fixed bit $c$ indicates whether $xy$ is present. For $\ell\ge1$ add the path $x,p_1,\ldots,p_\ell,y$ with all its internal vertices of degree two, obtaining $G_\ell$. Define $G_0$ to include the edge $xy$ exactly once, regardless of $c$. A fort of $D$ is \emph{clean} if neither its $X$ count nor its $Y$ count is one. Let $b$ count inclusion-minimal clean forts, which need not be minimal among all forts of $D$. They are exactly the minimal forts of $G_\ell$ missing the whole displayed path, including the ends.

\begin{theorem}\label{th:path}
For $r_\ell=m(G_\ell)-b$ and every $\ell\ge1$,
\[
 r_\ell\ge1,\qquad r_{\ell+3}=r_{\ell+1}+r_\ell .
\]
Moreover $m(G_3)\ge1+\min\{m(G_0),m(G_1)\}$.
\end{theorem}
\begin{proof}
Positivity follows from Corollary~\ref{cor:size} at $p_1$, since its closed neighborhood lies on the displayed path. For ordinary paths the Padovan recurrence is known~\cite{becker}. We derive the boundary conditions for this setting.

Let $W$ be the selected vertices of $D$ and $a,d$ the membership bits of $x,y$. Call $(W,a,d)$ admissible if $W$ contains no clean fort and
\[\begin{aligned}
 |N_D(u)\cap W|+a\ind{u\in X}+d\ind{u\in Y}&\ne1 &&(u\in D-W),\\
 |W\cap X|+cd&\ge1 &&(a=0),\\
 |W\cap Y|+ca&\ge1 &&(d=0).
\end{aligned}\]
Here $u\in D-W$ abbreviates $u\in V(D)\setminus W$. A fort meeting the path has no consecutive zeros in its membership word, since two zeros propagate to both ends through the internal vertices. An absent endpoint therefore has its path neighbor present, giving the last two tests. For minimality a clean subfort is forbidden, as is a triple $111$, since its internal middle vertex could be removed. Conversely, an admissible choice and a word with the prescribed ends avoiding $00$ and $111$ give a fort. In any subfort the internal ones are locked. Indeed the subfort cannot miss the path and changing an internal one to zero requires both neighbors to be ones already in the original word.

Use the states $01,10,11$, in that order. For initial state $(a,p)$ and final state $(q,d)$, define $H_{(a,p),(q,d)}$ as the number of admissible $W$ for which no different admissible triple $(W',a',d')$ has
\[
 W'\subseteq W,\qquad 1-p\le a'\le a,\qquad 1-q\le d'\le d .
\]
The lower bounds are exactly the endpoint conditions for avoiding $00$ when the internal bits are fixed. Dropping an endpoint cannot create $111$. Thus this criterion accounts for every possible proper subfort, including changes only to endpoints. The transition matrix for the words is
\[
 P=\begin{pmatrix}0&1&1\\1&0&0\\0&1&0\end{pmatrix},
 \qquad P^3=P+\mathrm{Id},\qquad
 r_\ell=\sum_{i,j}H_{ij}(P^\ell)_{ij}.
\]
A word has $\ell$ transitions, including the case $\ell=1$, where $p=q$. This proves the recurrence.

It remains to consider $r_3-r_1=\operatorname{tr}H$. A positive trace suffices. If the trace vanishes, no admissible triple selects exactly one end. Otherwise an inclusion-minimal exterior for that choice contributes at the diagonal pair $10,10$ or $01,01$. Some admissible triple must omit both ends, since otherwise positivity leaves only the two-end choice and an inclusion-minimal exterior contributes at $11,11$. Hence there is a minimal fort of $G_3$ with word $01010$.

Every minimal fort of $G_0$ meeting an end now uses both. If it used only one, the other would need an exterior contact in addition to the direct edge, yielding an admissible one-end triple for either value of $c$. A fort using both ends lifts to $G_3$ with word $10101$ and unchanged exterior. For a minimal fort the lift is minimal, since both ends are locked and a smaller exterior would contradict minimality in $G_0$. These distinct lifts, the $b$ clean forts and the extra $01010$ fort give $m(G_3)\ge m(G_0)+1$.
\end{proof}

The positivity of $r_\ell$ guarantees a minimal fort meeting the path. The next observation gives additional control over which endpoint can be omitted. For instance, any admissible triple with $d=0$ extends to a fort with word $01010$ or $10110$ for $\ell=3$, according to $a$. A minimal subfort still meets the path and omits $y$.

\begin{corollary}[Omitting a prescribed end]\label{cor:end}
If $D$ has a minimal fort $K$ with $|K\cap Y|=1$ and $K\cap X=\varnothing$, then there is an admissible triple with $d=0$.
\end{corollary}
\begin{proof}
Use $E=D-N_D[K]$ as in Proposition~\ref{pr:degree2}. If some minimal fort $L$ of $E$ has exactly one contact in $X$, take $(K\cup L,0,0)$. A clean subfort meeting $L$ must use it all and would have one $X$ contact. One contained in $K$ would have one $Y$ contact. Otherwise apply Lemma~\ref{lem:weight} on $E$ with weights indicating membership in $X$ and take $(K\cup U,1,0)$. A clean subfort could use none of $U$, leaving only $K$, again impossible. In both cases the neighbors of $K$ outside it see at least two members, the tests in $E$ follow by construction, and each omitted endpoint has an exterior contact.
\end{proof}

\begin{corollary}\label{cor:path}
A smallest counterexample to $3m\ge n$ has no invisible degree-two vertex and no path $x,p,q,r,y$ on five distinct vertices with $p,q,r$ all of degree two.
\end{corollary}
\begin{proof}
Use Proposition~\ref{pr:degree2} for an invisible degree-two vertex and Theorem~\ref{th:path} for $G_3$, choosing the smaller of the two comparison counts. For $\ell\ge4$ the recurrence also gives $m(G_\ell)\ge m(G_{\ell-2})+1$. The graphs used for comparison are simple, and in each case the smaller order drops by at most three while the count drops by at least one.
\end{proof}

The distinct-endpoint condition matters. In a four-cycle attached to the rest of the graph at a single vertex, the walk through the other three vertices returns to that same attachment vertex. The path condition alone therefore does not exclude this configuration.

\subsection*{Forests}

\begin{theorem}\label{th:forest}
Every forest satisfies $n\le Z+2\lambda$.
\end{theorem}
\begin{proof}
The three quantities are additive over components. Indeed, each minimal fort lies in a single component, so sequences can be concatenated and restricted componentwise. We induct on the order, reducing to a tree. The assertion is immediate for orders one and two. Otherwise let $b$ be the second vertex of a longest path. Every neighbor of $b$ except possibly the next vertex is a leaf, since a longer branch would extend the path.

Write $a_1,\ldots,a_r$ for the leaves at $b$ and delete them together with $b$ to obtain $G'$. Use primes for its parameters. Each $K\in\M(G')$ lifts to $K$ if $b$ does not see it exactly once, and to $K\cup\{a_r\}$ otherwise. The indicated set passes the test at $b$ and all other outside tests. Any subfort must meet $K$, since the singleton leaf fails at $b$. Its intersection with $K$ is a fort of $G'$ and hence equals $K$. This proves minimality of the lift.

We have $Z'\le Z-r+1$. A minimum winning set meets every pair of these leaves, hence contains at least $r-1$ of them. If it contains $b$ or all $r$ leaves, at least $r$ seeds are deleted. Only $b$ can force into $G'$ from outside, so adding its target in $G'$ if necessary suffices. Otherwise label the missing leaf $a_r$. The surviving seeds meet each lift inside $K$, so they win $G'$.

If $r\ge2$, use the lifts to carry over a longest sequence of picks in $G'$, then pick $a_1,\ldots,a_{r-1}$ with witnesses $\{a_i,a_{i+1}\}$. Thus $\lambda\ge\lambda'+r-1$. The increase in $Z+2\lambda$ is at least $3(r-1)\ge r+1$. If $r=1$ and $b$ is visible, pick $b$ first, then use the lifts, which avoid $b$. This gives $\lambda\ge\lambda'+1$ and $Z\ge Z'$, enough for the two deleted vertices.

It remains that $r=1$ and $b$ is invisible, so $b$ has degree two. Instead delete $N[b]$ to obtain $D$. By Proposition~\ref{pr:degree2} every minimal fort of $D$ survives, and a visible neighbor of $b$ can be picked before a longest sequence in $D$. Also $Z(D)\le Z-1$. Indeed, some minimum winning set meets $N[b]$, since if one misses it then $a_1$ is forced and never acts, so its reversal contains $a_1$. Restrict such a set to $D$ and use survival of the minimal forts. This accounts for all three deleted vertices and completes the induction.
\end{proof}

Equality holds for the three-vertex path and for disjoint unions of such paths. Since $Z\le\lambda\le m$, the theorem implies the bound of Cameron and Li for trees.

\subsection*{Counting across a cut vertex}

Suppose $G=G_1\cup G_2$ with $V(G_1)\cap V(G_2)=\{c\}$. In each piece $G_i$, write $g_i$ for the number of minimal forts avoiding $c$ and $b_i$ for the size of $\mathcal B_c$ computed in that piece. Among the minimal forts containing $c$, let $q_i$ count those containing a member of this local $\mathcal B_c$ and $p_i$ count the others. (These numbers are unrelated to the vertices $b_i$ and $p_i$ used above.)

\begin{proposition}\label{pr:cut}
With this notation,
\[
 m(G)=g_1+g_2+b_1b_2+p_1p_2+p_1q_2+q_1p_2.
\]
\end{proposition}
\begin{proof}
A minimal fort avoiding $c$ and confined to one side contributes to $g_1+g_2$, and each such local fort stays minimal. If it meets both sides, the two nonempty parts are forts after deletion of $c$ in their respective pieces. Each has exactly one contact with $c$, since otherwise it is a fort by itself in $G$. Each is minimal after deletion of $c$. Indeed, a smaller fort would either pass the test at $c$ alone or do so together with the other part. Conversely any pair of local one-contact minimal forts gives a minimal fort of $G$, since a subfort must retain each part it meets and neither part alone suffices. This accounts for $b_1b_2$.

A fort containing $c$ restricts to a fort containing $c$ on each side. Both restrictions must be minimal if the global fort is minimal. A smaller local fort avoiding $c$ works alone, and one containing $c$ can replace its side. Conversely, joining two minimal local forts through $c$ gives a fort with no smaller subfort containing $c$ or confined to one side. By the preceding paragraph the only possible obstruction is a pair of one-contact forts, one contained on each side. Excluding the $q_1q_2$ such pairs of restrictions gives the formula.
\end{proof}

\subsection*{Removing two consecutive vertices of degree two}

Corollary~\ref{cor:path} excludes three consecutive vertices of degree two in a smallest counterexample. For two of them we obtain strong restrictions.

\begin{theorem}\label{th:double}
Let $xy$ be an edge of $G_0$, and let $G_2$ arise from $G_0$ by replacing $xy$ by a path $x,p,q,y$ with new vertices $p,q$. Then
\[
 m(G_2)\ \ge\ m(G_0)+|\{F\in\M(G_0): x,y\in F\}|.
\]
\end{theorem}
\begin{proof}
For $F\in\M(G_0)$ we define one or two sets $J$ with $J\setminus\{p,q\}=F$. If $x,y\notin F$, let $J=F$. If only $x$ is in $F$, let $J=F\cup\{q\}$. If only $y$ is in $F$, let $J=F\cup\{p\}$. If $x,y\in F$, take both $F\cup\{p\}$ and $F\cup\{q\}$. Since $F$ can be recovered from $J$, all these sets are distinct. We show that they are minimal forts of $G_2$. Put $W=F\setminus\{x,y\}$. Vertices other than $x,y,p,q$ have the same neighbors in $J$ as in $F$, so only the tests at $x,y,p,q$ matter. Let $J'\subseteq J$ be a minimal fort of $G_2$ and $W'=J'\setminus\{x,y,p,q\}\subseteq W$.

If $x,y\notin F$, the claim is clear, since $x,y$ have the same neighbors in $W$ in both graphs.

Let $x\in F$ and $y\notin F$. In $G_0$ the vertex $y$ sees $x$, so it sees a member of $W$. In $G_2$ it sees $q$ and this member, and $p$ sees $x$ and $q$. So $J$ is a fort. The test at $p$ shows that $J'$ contains both or none of $x,q$. If none, then $J'=W'$ is a fort of $G_0$ properly contained in $F$, which is impossible. So $J'=W'\cup\{x,q\}$, and by the test at $y$ some vertex of $W'$ is adjacent to $y$. Then $W'\cup\{x\}$ is a fort of $G_0$, since $y$ sees $x$ and a member of $W'$. Hence $W'=W$ and $J'=J$. The case $y\in F$, $x\notin F$ is symmetric.

Let $x,y\in F$ and, by symmetry, $J=F\cup\{p\}$. The only vertex among $x,y,p,q$ outside $J$ is $q$, which sees $p$ and $y$, so $J$ is a fort. If $p\notin J'$, the tests at $p$ and $q$ give $x,y\notin J'$, and $J'=W'$ is a fort of $G_0$ properly contained in $F$, which is impossible. So $p\in J'$, and the test at $q$ gives $y\in J'$. If $x\notin J'$, then $x$ sees $p$ and hence a member of $W'$. So $W'\cup\{y\}$ is a fort of $G_0$ properly contained in $F$, again impossible. So $x\in J'$. Then $W'\cup\{x,y\}$ is a fort of $G_0$, which gives $W'=W$ and $J'=J$.
\end{proof}

\begin{corollary}\label{cor:double}
Let $G$ be a counterexample to $n\le3m$ with the fewest vertices, and let $x,p,q,y$ be a path on four distinct vertices such that $p,q$ have degree two and $xy$ is not an edge. Let $G_0$ arise from $G-\{p,q\}$ by adding the edge $xy$. Then $m(G)=m(G_0)$, $n(G)\in\{3m(G)+1,3m(G)+2\}$, no minimal fort of $G_0$ contains both $x$ and $y$, and every minimal fort of $G$ meets the path in $\varnothing$, $\{x,q\}$ or $\{p,y\}$.
\end{corollary}
\begin{proof}
By minimality of $G$ we have $n(G)-2\le3m(G_0)$, and Theorem~\ref{th:double} gives $m(G_0)\le m(G)$. So $3m(G)+1\le n(G)\le3m(G_0)+2\le3m(G)+2$, which gives $m(G_0)=m(G)$ and the possible values of $n(G)$. Then the theorem shows that no minimal fort of $G_0$ contains both $x$ and $y$, and that the $m(G)$ sets constructed in its proof are all minimal forts of $G$.
\end{proof}

\section{Cores and small cases}\label{sec:cores}

This section and the next five study a counterexample to $n\le3m$ with the fewest vertices. A \emph{core} is a graph consisting of a 2-connected graph $B$ (with at least three vertices) and at most one leaf attached to each vertex of $B$, such that every vertex carrying a leaf lies in no minimal fort of the core.
\begin{theorem}\label{core} If $n\le3m$ holds for every induced core of $G$, then it holds for $G$. In particular, a counterexample to the conjecture with the fewest vertices is a core.\end{theorem}
\begin{theorem}\label{disjoint} If the minimal forts of $G$ are pairwise disjoint, then $n\le3m$.\end{theorem}
\begin{theorem}\label{few} A core with at most three minimal forts has at most nine vertices.\end{theorem}
\begin{corollary}\label{twelve} A counterexample with the fewest vertices has at least four minimal forts and at least thirteen vertices. So $n\le3m$ holds for all graphs with at most twelve vertices.\end{corollary}
\begin{theorem}[computer-assisted]\label{four} A graph with exactly four minimal forts has at most twelve vertices.\end{theorem}
\begin{corollary}[computer-assisted]\label{fifteen} A counterexample with the fewest vertices has at least five minimal forts and at least sixteen vertices. So $n\le3m$ holds for all graphs with at most fifteen vertices.\end{corollary}
Equality in Theorem~\ref{disjoint} holds when two leaves are attached to every vertex of any graph. If the minimal forts are pairwise disjoint, then $m=Z$~\cite[Observation 3.5]{chkms}, so the theorem reads $n\le3Z$. Theorems \ref{core}--\ref{few} and Corollary~\ref{twelve} are proved without computer search. The proof of Theorem~\ref{four} reduces it to a finite check, which is carried out by a program inside Lean (Section~\ref{secfour}).

\subsection*{Weighted graphs}
Contracting a vertex of degree two can create parallel edges. We therefore let every edge be \emph{light} (weight 1) or \emph{heavy} (weight 2). Ordinary graphs have only light edges, and $G$ has $n$ vertices and $m$ minimal forts as before. A nonempty set $F$ is a fort if no vertex outside $F$ has total weight exactly 1 into $F$. In Sections~\ref{sec:cores}--\ref{secfour}, unless stated otherwise, \emph{graph} means a graph with light and heavy edges, and the definitions of $m$, minimal forts and spoilers are read accordingly. In a core we also require that every vertex has a light neighbor. So leaves have light edges. We use the following trivial fact all the time.

\smallskip\noindent($*$) If $F$ is a fort, $x\notin F$ and $x$ has a light neighbor $y\in F$, then $x$ has another neighbor in $F$.\smallskip

Color some vertices blue and the others white. A blue vertex \emph{can force} if its total weight to the white vertices is 1. It then has exactly one white neighbor, by a light edge, and turns it blue. If no blue vertex can force and there are white vertices, these form a fort. Hence:

\smallskip\noindent($**$) If a set $E$ meets every minimal fort and is not the whole vertex set, then some vertex of $E$ has exactly one neighbor outside $E$, and that edge is light.\smallskip

\noindent In this case, repeated forcing turns all vertices blue, so $E$ wins.

A spoiler of $v$ is now a minimal fort of $G-v$ into which $v$ has total weight 1. For ordinary graphs the next lemma is contained in Theorem~\ref{th:del}.
\begin{lemma}\label{vis} A vertex without spoilers lies in a minimal fort.\end{lemma}
\begin{proof} Suppose that $v$ has no spoiler and lies in no minimal fort. Then $G$ and $G-v$ have the same minimal forts. Let $S$ be a smallest set that meets all of them, and color it blue. As long as white vertices remain, a blue vertex other than $v$ can force. Otherwise the white set would be a fort of $G$ (if $v$ is white) or of $G-v$ (if $v$ is blue), and would contain a minimal fort missed by $S$. So $S$ wins without $v$ acting. Let $A$ be the set of vertices that acted. Running the forces backwards shows that the complement of $A$ also wins: when $x$ forced $y$, all other neighbors of $x$ were blue, so in reverse order $x$ is the only white neighbor of $y$. So this complement meets all minimal forts. It has $|S|$ vertices and contains $v$. As $v$ lies in no minimal fort, we can remove it, which contradicts the choice of $S$.\end{proof}

\section{Reduction to cores}\label{sec:reduction}
\subsection*{Local reductions}
\begin{lemma}\label{local} Let $G$ be a graph.
\begin{enumerate}[label=(\alph*)]
\item If $s$ has no light neighbor, then $m(G-s)\le m(G)-1$.
\item Let $s$ be a leaf with a light edge to $p$. Then $m(G-s-p)\le m(G)$, and $m(G-s-p)\le m(G)-1$ if $p$ lies in a minimal fort.
\item Let $s$ have exactly the neighbors $p,q$, both by light edges. Let $G'$ arise by deleting $s$ and merging $q$ into $p$, where weights are added and capped at 2 and an edge $pq$ disappears. Then $m(G')\le m(G)$, and $m(G')\le m(G)-1$ if some minimal fort contains $s$ together with $p$ or $q$.
\item Let $a,u,b,y$ be a path with $a\ne y$ in which $ua$ and $by$ are light, $ub$ is heavy, and $u,b$ have no further neighbors. Then $m(G-\{a,u,b,y\})$ is at most the number of minimal forts of $G$ that contain neither $a$ nor $y$.
\end{enumerate}\end{lemma}
\begin{proof} (a) $\{s\}$ is a minimal fort. Every minimal fort of $G-s$ is a minimal fort of $G$, since $s$ has no weight 1 into any set.

(c) Write $\pb$ for the merged vertex. We show that every minimal fort $X$ of $G'$ is the image of a minimal fort $F$ of $G$ that does not contain $s$ together with $p$ or $q$. Here the image of $F$ is $F\setminus\{s\}$ with $p,q$ replaced by $\pb$. This gives both claims.

If $\pb\in X$, replace $\pb$ by $p$ and $q$. For every other vertex the weight is 1 before if and only if it is 1 after, and $s$ sees $p$ and $q$. So we get a fort $Y$ with $s\notin Y$. Let $F\subseteq Y$ be a minimal fort. By ($*$) at $s$, $F$ contains both of $p,q$ or neither. If both, the image of $F$ is a fort of $G'$. If neither, then $p$ and $q$ do not have weight 1 into $F$, hence $\pb$ does not either, and $F$ is a fort of $G'$.

If $\pb\notin X$, let $\alpha,\beta$ be the weights of $p,q$ into $X$, so $\alpha+\beta\ne1$. If neither is 1, let $Y=X$. Otherwise both are at least 1, and we let $Y=X\cup\{s\}$. In both cases $Y$ is a fort of $G$. Let $F\subseteq Y$ be a minimal fort. It avoids $p$ and $q$. If $s\notin F$, then $F$ is a fort of $G'$ as before. If $s\in F$, then by ($*$) $p$ and $q$ have further neighbors in $F$. So $F\setminus\{s\}$ is nonempty, $\pb$ has weight at least 2 into it, and it is a fort of $G'$. In all cases the image of $F$ is a fort of $G'$ inside $X$ and equals $X$.

(b) The proof is the same and shorter. A minimal fort $X$ of $G-s-p$ is a fort of $G$, or $X\cup\{s\}$ is one if $p$ has weight 1 into $X$. A minimal fort $F$ inside it avoids $p$, and $F\setminus\{s\}=X$.

(d) Let $X$ be a minimal fort of the smaller graph. Add $u$ if $a$ has weight 1 into $X$, and add $b$ if $y$ has weight 1 into $X$. The result is a fort of $G$: the vertices $u$ and $b$ see each other by a heavy edge, $a$ and $y$ are not in the set, and no other vertex sees $u$ or $b$. Let $J$ be a minimal fort inside it. It avoids $a$ and $y$. It is not contained in $\{u,b\}$, since $a$ or $y$ would have weight 1 into it. So $J\setminus\{u,b\}$ is a fort of the smaller graph inside $X$ and equals $X$.\end{proof}
\begin{corollary}\label{twins} Let $s$ be as in (c), and let $r\ne s$ have exactly the neighbors $p,q$, by edges of any weight. Then there is a graph with $n-3$ vertices and at most $m-1$ minimal forts. The same holds if two leaves with light edges are attached to one vertex.\end{corollary}
\begin{proof} After the contraction $r$ sees only $\pb$, by a heavy edge. Delete it by (a). For two leaves $s,r$ at $p$, delete $s,p$ by (b), and then $r$ by (a).\end{proof}

\subsection*{Cut vertices}
Let $G=G_1\cup G_2$, where $G_1$ and $G_2$ share only the vertex $c$ and there is no edge between $G_1-c$ and $G_2-c$. We use the notation of Proposition~\ref{pr:cut}. So $g_i$ is the number of minimal forts of $G_i$ avoiding $c$, $b_i$ is the number of spoilers of $c$ in $G_i$, and among the minimal forts of $G_i$ through $c$ there are $q_i$ that contain a spoiler of $c$ and $p_i$ that do not. We call the latter \emph{unspoiled}. Related descriptions of minimal forts at a shared vertex appear in \cite{becker,dk}.
\begin{lemma}\label{glue} \begin{enumerate}[label=(\roman*)]
\item The following are pairwise different minimal forts of $G$: the minimal forts of $G_1$ and of $G_2$ avoiding $c$, the unions of a spoiler of $c$ in $G_1$ and one in $G_2$, and the unions of an unspoiled fort of one side and a minimal fort through $c$ of the other.
\item $m(G_i)=g_i+p_i+q_i$ and $m(G_i-c)\le g_i+b_i$. If $G_i$ has no unspoiled fort, then adding a leaf at $c$ with a light edge gives a graph with at most $g_i+b_i$ minimal forts.
\end{enumerate}\end{lemma}
\begin{proof} (i) This is the lower bound in Proposition~\ref{pr:cut}. We give the argument with weights. A minimal fort of $G_1$ avoiding $c$ is a fort of $G$, since vertices of $G_2-c$ do not see it, and it is minimal. Let $L_1,L_2$ be spoilers of $c$ in the two sides. Then $c$ has weight 2 into $L_1\cup L_2$, and all other vertices pass the test on their side. Let $J\subseteq L_1\cup L_2$ be a fort. If $J$ meets $G_i$, then $J\cap V(G_i)$ is a fort of $G_i-c$ inside $L_i$ and equals $L_i$. If $J$ met only one side, $c$ would have weight 1 into it. So $J=L_1\cup L_2$. Let $F_1$ be unspoiled and let $F_2$ be a minimal fort of $G_2$ through $c$. Their union is a fort. Let $J$ be a fort inside it. If $c\in J$, both parts of $J$ are forts of the sides and $J$ is the union. If $c\notin J$ and $J$ meets $G_1$, then $J\cap V(G_1)$ contains a minimal fort of $G_1-c$ inside $F_1$. This is a spoiler of $c$ or a fort of $G_1$, and both are impossible. So $J\subseteq F_2\setminus\{c\}$ is a fort of $G_2$, a contradiction.

(ii) A minimal fort of $G_i-c$ is a spoiler of $c$ or a minimal fort of $G_i$. For the last claim let $\ell$ be the new leaf and let $X$ be a minimal fort of the new graph. If $\ell\notin X$, then $c\notin X$, and $X$ is a minimal fort of $G_i$ avoiding $c$. Let $\ell\in X$. If $c\in X$, then $X\setminus\{\ell\}$ is a fort of $G_i$. It contains a minimal fort of $G_i$ that avoids $c$, or one through $c$, which contains a spoiler $L$ by assumption. In the first case $X$ would contain a smaller fort, and in the second $L\cup\{\ell\}$ is one. So $c\notin X$, and $X\setminus\{\ell\}\neq\varnothing$ by ($*$). It is a fort of $G_i-c$ and contains a minimal fort $L$ of $G_i-c$. If $L$ were a fort of $G_i$, it would be a smaller fort inside $X$. So $L$ is a spoiler, and $X=L\cup\{\ell\}$ by minimality.\end{proof}
\begin{lemma}\label{step} Suppose that $n\le3m$ holds for $G_i$, for $G_i-c$ and, if $c$ has a light neighbor in $G_{3-i}$, for $G_i$ with a leaf at $c$ (light edge), $i=1,2$. Then it holds for $G$.\end{lemma}
\begin{proof} Let $V_i=n(G_i)-1$, so $n(G)=V_1+V_2+1$.

\emph{Case A: $p_1\ge1$, and $b_1=0$ or $b_2\ge1$.} Then $b_1b_2\ge b_1$, and Lemma~\ref{glue}(i) gives $m(G)\ge g_1+g_2+b_1+p_2+q_2$. As $V_1\le3(g_1+b_1)$ and $V_2+1\le3(g_2+p_2+q_2)$, we get $n(G)\le3m(G)$. The same holds with the sides exchanged.

\emph{Case B: some $b_i=0$,} say $b_1=0$. By Lemma~\ref{vis}, $c$ lies in a minimal fort of $G_1$. It is unspoiled, so Case A applies.

\emph{Case C: $b_1,b_2\ge1$.} If some side has an unspoiled fort, Case A applies. Otherwise suppose first that $c$ has a light neighbor on both sides. Lemma~\ref{glue}(ii) gives $V_i+2\le3(g_i+b_i)$. So $n(G)\le3(g_1+g_2+b_1+b_2)-3\le3(g_1+g_2+b_1b_2)\le3m(G)$, because $b_1+b_2-1\le b_1b_2$. A side without a light neighbor of $c$ has no spoiler of $c$, so nothing else can occur.\end{proof}
\begin{proof}[Proof of Theorem \ref{core} (for graphs with light and heavy edges)] We use induction on $n$. All smaller induced subgraphs satisfy the claim. If $n\le3$, use $m\ge1$. If $G$ is disconnected, both $n$ and $m$ add over the parts. If some vertex has no light neighbor, or a leaf is attached to a vertex in a minimal fort, or two leaves are attached to one vertex, use Lemma~\ref{local}(a),(b) or the last claim of Corollary~\ref{twins}. (The graphs that arise there are induced subgraphs of $G$.)

Suppose that a vertex $c$ has exactly two neighbors, a leaf $x$ and another vertex $y$. Split $G$ at $y$ into the path $x\,c\,y$ and $G-x-c$. If one of the sides has no spoiler of $y$, Case B applies. Otherwise $cy$ is light, $\{x,y\}$ is an unspoiled fort of the path, and Case A applies. Neither case needs the graphs with a leaf at $y$.

Now let $B$ be $G$ without its leaves. By the above, every vertex of $B$ has two neighbors in $B$, and $B$ is connected. If $B$ is 2-connected, $G$ is a core. Otherwise choose a cut vertex $c$ of $B$ and a component of $B-c$. Split $G$ at $c$, with this component and its leaves on one side. Both sides contain at least two vertices of $B$ besides $c$. So a side with an additional leaf at $c$ is isomorphic to a proper induced subgraph of $G$ in which a light neighbor of $c$ on the other side serves as the leaf. Apply Lemma~\ref{step}.\end{proof}
\begin{proposition}\label{small} Let $G$ be an ordinary graph that violates $n\le3m$ while all its proper induced subgraphs satisfy it. Then $G$ is a core. For every nonempty set $S$ of at most three vertices, $m(G-S)\ge m(G)$. Every vertex has a spoiler, and it has at least as many spoilers as there are minimal forts through it.\end{proposition}
\begin{proof} The first claim is Theorem~\ref{core}. As $n-|S|\le3m(G-S)$ and $n\ge3m(G)+1$, we get $m(G-S)>m(G)-|S|/3$. Let $t$ minimal forts contain $v$, and let $v$ have $s$ spoilers. Then $m(G)\le m(G-v)\le m(G)-t+s$, so $t\le s$. If $s=0$, then $t\ge1$ by Lemma~\ref{vis}, a contradiction.\end{proof}

\subsection*{The same reduction for $n\le Z+2\lambda$}
Theorem~\ref{th:forest} suggests the stronger inequality $n\le Z+2\lambda$, which we discuss in Section~\ref{sec:questions}. It can be reduced to cores as well. In this subsection all graphs are ordinary. Put $s(X)=Z(X)+2\lambda(X)-n(X)$.
\begin{theorem}\label{th:lamcore} If $s(X)\ge2$ for every induced core $X$ of $G$, then $n\le Z+2\lambda$, and hence $n\le3m$, for $G$.\end{theorem}
Let $c$ be a cut vertex of $G=Q\cup H$ with $V(Q)\cap V(H)=\{c\}$. Write $Q^+$ for $Q$ with a leaf $a$ attached at $c$. We use the three kinds of minimal forts in Lemma~\ref{glue}(i). By the proof of Lemma~\ref{glue}(ii), if $Q$ has no unspoiled fort, the minimal forts of $Q^+$ are the minimal forts of $Q$ avoiding $c$ and the sets $L\cup\{a\}$ with $L$ a spoiler of $c$ in $Q$. Conversely, these sets are minimal forts of $Q^+$.

\begin{lemma}\label{inv} If $c$ is invisible in $H$, then $s(G)\ge s(H)+s(Q-c)$.\end{lemma}
\begin{proof} By Lemma~\ref{vis}, $c$ has a spoiler $M$ in $H$. Perform a longest pick sequence of $Q-c$, replacing each witness $L$ that is a spoiler by $L\cup M$, and then a longest one of $H$, whose witnesses avoid $c$. So $\lambda(G)\ge\lambda(Q-c)+\lambda(H)$. Let $S$ be a minimum winning set of $G$. As $S$ meets all sets $L\cup M'$ for spoilers $L$ in $Q$ and $M'$ in $H$, $S\setminus\{c\}$ meets all spoilers of one side. If that side is $Q$, then $S$ wins $Q-c$ and $H$ in disjoint parts. If it is $H$, then $|S\cap V(H-c)|\ge Z(H-c)=Z(H)+1$ by Theorem~\ref{th:del}, and $|S\cap V(Q-c)|\ge Z(Q-c)-1$, since adding the target of $c$ gives a winning set of $Q-c$. So $Z(G)\ge Z(Q-c)+Z(H)$. Finally $n(G)=n(Q-c)+n(H)$.\end{proof}

\begin{lemma}\label{leafl} Suppose that $Q$ has no unspoiled fort and that $c$ has spoilers in both sides. Then $s(G)\ge s(Q^+)+s(H-c)-2$. If $c$ is visible in $G$, then $s(G)\ge s(Q^+)+s(H-c)$.\end{lemma}
\begin{proof} \emph{Bound on $Z$.} A minimum winning set $S$ of $G$ meets, outside $c$, all spoilers of $Q$ or all of $H$. In the first case $S\cap V(Q-c)$ wins $Q^+$ and $|S\cap V(H-c)|\ge Z(H-c)-1$. In the second, $S\cap V(H-c)$ wins $H-c$, and $S\cap V(Q-c)$ together with $a$ wins $Q^+$. So $Z(G)\ge Z(Q^+)+Z(H-c)-1$.

\emph{Bound on $\lambda$.} Take a longest pick sequence of $Q^+$, and let $L\cup\{a\}$ be its last witness that contains $a$, with pick $w$. Perform the picks before $w$ with a fixed spoiler $M$ of $H$ in place of $a$. Skip $w$, and perform a longest pick sequence of $H-c$ with $L$ as partner of its spoilers. Then finish with the remaining picks, whose witnesses are minimal forts of $Q$ avoiding $c$. If $a$ was picked, this was $w$, since later witnesses avoid $a$. If no witness contains $a$, start with the sequence of $H-c$, with any spoiler of $Q$ as partner, and then perform all picks of $Q^+$. So $\lambda(G)\ge\lambda(Q^+)+\lambda(H-c)-1$. No witness contains $c$, so if $c$ is visible in $G$, it can be picked first, and the loss of 1 disappears.

As $n(G)=n(Q^+)+n(H-c)-1$, the claims follow.\end{proof}

\begin{lemma}\label{spl} Suppose that $c$ is visible in $Q$ and that some minimal fort $K$ of $H$ through $c$ has the property that $F\cup K$ is a minimal fort of $G$ for all minimal forts $F$ of $Q$ through $c$. Then $s(G)\ge s(Q)+\min\{s(H),s(H-c)\}-2$.\end{lemma}
\begin{proof} \emph{Bound on $Z$.} We show $Z(G)\ge Z(Q)+Z(H)-1$. Let $S$ be a minimum winning set of $G$. For each side $X$, $S\cap V(X)$ together with $c$ wins $X$. This suffices if $c\in S$. If $c\notin S$, it suffices that $S\cap V(X)$ wins $X$ for one side. Otherwise $S$ misses minimal forts $F\ni c$ of $Q$ and $K'\ni c$ of $H$. If one of them is unspoiled, $S$ misses $F\cup K'$. If not, they contain spoilers $L$, $M$, and $S$ misses $L\cup M$. Both are impossible.

\emph{Bound on $\lambda$.} Some longest pick sequence of $Q$ picks $c$: at the last moment when $c$ lies in a minimal fort avoiding the earlier picks, replace the next pick by $c$. The later witnesses avoid $c$, so they are not affected. Let $F$ be the witness for $c$. Perform the picks before $c$, with $F'\cup K$ in place of a witness $F'\ni c$. If $F$ contains a spoiler $L$, pick $c$ with $F\cup K$, and perform a longest pick sequence of $H-c$ with partner $L$. If $F$ is unspoiled, omit this pick and perform a longest pick sequence of $H$, with $F\cup K'$ in place of a witness $K'\ni c$. In both cases finish with the remaining picks of $Q$. So $\lambda(G)\ge\lambda(Q)+\lambda(H-c)$ or $\lambda(G)\ge\lambda(Q)+\lambda(H)-1$.

In the second case $n(G)=n(Q)+n(H)-1$ gives $s(G)\ge s(Q)+s(H)-2$. In the first, use $Z(H)\ge Z(H-c)-1$ and $n(G)=n(Q)+n(H-c)$ to get $s(G)\ge s(Q)+s(H-c)-2$.\end{proof}

\begin{lemma}\label{lstep} Let $c$ have neighbors in $Q-c$ and in $H-c$. Suppose that $s\ge0$ for $Q$, $Q-c$, $H$, $H-c$ and $H^+$. Suppose also:
\begin{enumerate}[label=(\arabic*)]\item if every vertex of $Q-c$ that is visible in $Q$ is visible in $G$, then $s(Q)\ge2$;
\item if $c$ is invisible in $Q^+$ and every vertex of $Q-c$ that is visible in $Q^+$ is visible in $G$, then $s(Q^+)\ge2$.\end{enumerate}
Then $s(G)\ge0$.\end{lemma}
\begin{proof} \emph{Case 1: $H$ has a fort $K$ as in Lemma~\ref{spl}.} If $c$ is invisible in $Q$, use Lemma~\ref{inv} with the sides exchanged. Otherwise (1) applies, because a minimal fort of $Q$ through $c$ extends by $K$ and the others are minimal forts of $G$. So $s(Q)\ge2$, and Lemma~\ref{spl} gives $s(G)\ge0$.

\emph{Case 2: there is no such $K$.} By Lemma~\ref{glue}(i), $H$ has no unspoiled fort. If $c$ is invisible in $H$, use Lemma~\ref{inv}. Let $c$ be visible in $H$. Its minimal forts through $c$ contain spoilers, so $c$ has a spoiler in $H$. It has one in $Q$ too, since otherwise all forts of $Q$ through $c$ are unspoiled and Case~1 applies. If $Q$ has an unspoiled fort, then $c$ is visible in $G$ by Lemma~\ref{glue}(i), and Lemma~\ref{leafl} with the sides exchanged gives $s(G)\ge s(H^+)+s(Q-c)\ge0$. If $Q$ has no unspoiled fort, $c$ is invisible in $Q^+$, and (2) applies, because $L\cup\{a\}$ can be replaced by $L\cup M$ for a spoiler $M$ in $H$. So $s(Q^+)\ge2$, and Lemma~\ref{leafl} gives $s(G)\ge s(Q^+)+s(H-c)-2\ge0$.\end{proof}

\begin{lemma}\label{deg2} Let $v$ be invisible with exactly two neighbors $x,y$. Then $s(G)\ge s(G-N[v])$.\end{lemma}
\begin{proof} Put $D=G-N[v]$. By Proposition~\ref{pr:degree2}, $\M(D)\subseteq\M(G)$. By Corollary~\ref{cor:size} some neighbor of $v$ is visible. Pick it first and then follow a longest pick sequence of $D$. So $\lambda(G)\ge\lambda(D)+1$. It remains to show $Z(G)\ge Z(D)+1$.

Let $S$ be a minimum winning set and $U=V(G)\setminus S$, so $U$ contains no fort. Hence for every nonempty $Q\subseteq U$ some vertex outside $Q$ has exactly one neighbor in $Q$. Call such a vertex a source for $Q$. We claim that for some $t\in\{x,y\}$ every nonempty $Q\subseteq U$ has a source other than $t$. Suppose not. Then there are nonempty $Q_1,Q_2\subseteq U$ such that $y$ is the only source for $Q_1$ and $x$ is the only source for $Q_2$. We have $y\notin Q_1$. If $v\notin Q_1$, then $v$ is not a source for $Q_1$, so $x\notin Q_1$ as well. Then $Q_1\subseteq V(D)$ is a fort of $D$. It contains a member of $\M(D)\subseteq\M(G)$, although $Q_1\subseteq U$, a contradiction. So $v\in Q_1$, and by symmetry $v\in Q_2$ and $x\notin Q_2$. Now $Q_1\cup Q_2$ is a fort. Indeed a vertex $z\notin Q_1\cup Q_2$ with $z\ne x,y$ sees each $Q_i$ zero or at least two times. If $z=y$, then $y$ is not a source for $Q_2$ and sees $v\in Q_2$, so it sees at least two vertices of $Q_2$. The case $z=x$ is symmetric. But $Q_1\cup Q_2\subseteq U$, a contradiction.

Say $t=y$. Then the forcing process from $S$ can be completed without $y$ acting. By reversal some minimum winning set $S'$ contains $y$. The set $S'\cap V(D)$ meets every member of $\M(D)\subseteq\M(G)$, so $Z(D)\le Z(G)-1$.\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lamcore}]
Use induction on $n$. All proper induced subgraphs of $G$ satisfy the assumption, hence $s\ge0$. For $1\le n\le3$ we have $Z,\lambda\ge1$ and $s(G)\ge0$. Let $n\ge4$. We are done in each of the following cases. If $G$ is disconnected, $s$ is additive. If a visible vertex $b$ carries leaves, delete $b$ and its leaves. The estimates in the proof of Theorem~\ref{th:forest} for this step do not use that $G$ is a forest. If $b$ has two leaves $a,a'$, use Lemma~\ref{inv} with $c=b$ and $H$ the path $a\,b\,a'$, in which $b$ is invisible. If there is an invisible vertex of degree two, use Lemma~\ref{deg2}. Otherwise let $B$ be $G$ without its leaves. Each vertex of $B$ has at most one leaf, is then invisible, and has at least two neighbors in $B$. In particular $B$ has at least three vertices, and it is connected.

If $B$ is 2-connected, $G$ is a core and $s(G)\ge2$. Otherwise choose a vertex $c$ of $B$ and a nonempty union $X$ of components of $B-c$, not all of them, with $|X|$ as small as possible over all $c$. Then $B_0=B[X\cup\{c\}]$ is 2-connected, since a part of $X$ that is separated in $B_0$, or in $B_0-d$ for some $d\in X$, from the rest and from $c$ would be a smaller choice. Let $Q$ consist of $B_0$ and the leaves at $X$, and let $H$ be induced by $c$ and all vertices outside $Q$. The graphs in Lemma~\ref{lstep} are proper induced subgraphs of $G$, where the leaf of $Q^+$ or $H^+$ is a neighbor of $c$ on the other side. Vertices of $X$ that carry a leaf are invisible in $G$. So under the assumption of (1), $Q$ is a core, and under that of (2), $Q^+$ is a core. Lemma~\ref{lstep} gives $s(G)\ge0$.
\end{proof}

\subsection*{Even cycles}
The constant 2 in Theorem~\ref{th:lamcore} cannot be replaced by a larger one, since the cycle $C_{2k}$ is a core with $s=2$. Indeed $Z=2$, and we show that $\lambda(C_n)=\lceil n/2\rceil$ for $n\ge3$. The forts of a cycle are the complements of independent sets, including the empty one. So the minimal forts are the complements of the maximal independent sets. Hence in a sequence of picks $w_1,\ldots,w_j$, there is for each $i$ a maximal independent set that contains $w_1,\ldots,w_{i-1}$ and not $w_i$.

\emph{Upper bound.} The picks $w_1,\ldots,w_{j-1}$ are independent, so $j-1\le\lfloor n/2\rfloor$. This is enough for odd $n$. Let $n=2k$ and suppose $j=k+1$. Then $w_1,\ldots,w_k$ are every second vertex of the cycle. A maximal independent set that contains $w_1,\ldots,w_{k-1}$ must contain $w_k$, since the two neighbors of $w_k$ are adjacent to other picks. This contradicts the choice of $w_k$.

\emph{Lower bound.} Let the vertices be $0,\ldots,n-1$ and $k=\lceil n/2\rceil$. Pick $0,2,\ldots,2k-4$ and then $1$. For the pick $2r$ with $0\le r\le k-2$, the set $\{0,2,\ldots,2r-2\}\cup\{2r+1\}$ is independent, and any maximal independent set containing it does not contain $2r$. For the last pick, take any maximal independent set containing $0,2,\ldots,2k-4$. These are $k$ picks.

\section{Pairwise disjoint minimal forts}
We prove Theorem~\ref{disjoint} for graphs with light and heavy edges. Let $\ell(x)$ be the set of light neighbors of $x$.
\begin{lemma}\label{rules} In each case below there is a graph $G'$ in the class with pairwise disjoint minimal forts, $n(G')\ge n-3$, $n(G')<n$ and $m(G')\le m-1$.
\begin{itemize}
\item[(P)] $\ell(s)=\{t\}$ and $\ell(t)=\{s\}$.
\item[(L)] $s\ne r$ and $\ell(s)=\ell(r)=\{b\}$.
\item[(M)] $s\ne r$, and $p\ne q$ lie in one minimal fort. Both $s$ and $r$ are joined to $p$ by a light edge and to $q$ by any edge, and $\ell(s),\ell(r)\subseteq\{p,q\}$.
\end{itemize}\end{lemma}
\begin{proof} In (P), $\{s,t\}$ is a fort. In (L) and (M), $\{s,r\}$ is a fort. In (L) and (M) it is minimal, since $b$ or $p$ has weight 1 into each single vertex. Call the minimal fort inside it $F_0$.

(P) Let $G'=G-\{s,t\}$. Into a set avoiding $s$ and $t$, both $s$ and $t$ have no light edge, so every fort of $G'$ is a fort of $G$. Hence the minimal forts of $G'$ are minimal forts of $G$ other than $F_0$.

(L) Let $G'=G-\{s,r,b\}$ and let $X$ be a minimal fort of $G'$. If $b$ has weight 1 into $X$, then $X\cup\{s\}$ is a fort of $G$, and otherwise $X$ is one. It contains a minimal fort $F$ of $G$. As $r\notin F$, $F\ne F_0$. By disjointness $s\notin F$, so $F\subseteq X$. Also $F$ is a fort of $G'$, so $F=X$.

(M) Delete $s$ and $r$ and merge $q$ into $p$. Weights to the new vertex $\pb$ are added and capped at 2. Let $X$ be a minimal fort of $G'$. If $\pb\in X$, replace $\pb$ by $p,q$. The weight of every other vertex is 1 before if and only if it is 1 after, and $s,r$ see both $p$ and $q$. So the result is a fort of $G$. Let $\pb\notin X$, and let $\alpha,\beta$ be the weights of $p$ and $q$ into $X$. As $X$ is a fort of $G'$, $\alpha+\beta\ne1$. If $\alpha,\beta\ne1$, then $X$ is a fort of $G$. Otherwise $\alpha,\beta\ge1$, and $X\cup\{s\}$ is a fort of $G$, since both $p$ and $q$ gain a neighbor. In all cases we get a fort of $G$ that contains a minimal fort $F$. As before $r\notin F$, so $F\ne F_0$ and $s\notin F$. By disjointness $F$ contains both of $p,q$ or neither. Its image in $G'$ is a fort contained in $X$, so it equals $X$. So every minimal fort of $G'$ is the image of a minimal fort of $G$ other than $F_0$.

In all cases the images are pairwise disjoint, which gives the claims.\end{proof}

\medskip Let $G$ be a counterexample with $n$ minimal. By Lemma~\ref{rules} no rule applies to $G$. A \emph{choice} $c$ picks one vertex $c(F)$ from every minimal fort $F$. Color the picked vertices blue and all others white. As every minimal fort contains a blue vertex, the white set contains no fort. So if no picked vertex can force, there are no white vertices, and $n\le m$. We construct such a choice, which is the contradiction.

Call a minimal fort $F$ \emph{bad} if every $s\in F$ can force for some choice with $c(F)=s$.
\begin{lemma}\label{dtype} Let $F$ be bad and $s\in F$. There is a minimal fort $K\ne F$ and there are $t\ne u$ in $K$ such that $s$ sees exactly $t$ and $u$ in $K$, the edge $st$ is light, and $\ell(s)\subseteq K$.\end{lemma}
\begin{proof} Take a choice in which $s=c(F)$ forces $t$. Then $t$ is the only white neighbor of $s$. In a minimal fort $K\ne F$ only $c(K)$ is blue. So by ($*$), if $s$ has a light neighbor $y\ne t$ in $K$, then $y=c(K)$ and the second neighbor is white, so $t\in K$. All other light neighbors of $s$ are white, and hence equal to $t$.

If $t$ lies in a minimal fort $K\ne F$, let $u$ be the second neighbor of $s$ in $K$ by ($*$). It is $c(K)$, and the claim follows. Otherwise $\ell(s)=\{t\}$. If $t\in F$, apply the same to $t\in F$. As $s\in\ell(t)$ and $s\in F$, the first case is impossible, so $\ell(t)=\{s\}$ and (P) applies. If $t$ lies in no minimal fort, ($*$) gives $r\in F$ with $r\ne s$ adjacent to $t$. The vertex $t$ is white in every choice, so whenever $r$ forces, it forces $t$. So $\ell(r)=\{t\}$ by the same argument, and (L) applies.\end{proof}

\begin{lemma}[one pick is given]\label{settle} Let $F$ be bad, $s\in F$ and let $K$ be as in Lemma~\ref{dtype}. For every $b\in K$ there is $r\in F$ that cannot force in any choice with $c(F)=r$ and $c(K)=b$.\end{lemma}
\begin{proof} A vertex with two white neighbors or a white heavy neighbor cannot force. If $b\notin\{t,u\}$, take $r=s$. If the neighbor of $s$ in $\{t,u\}\setminus\{b\}$, call it $p$, is joined to $s$ by a heavy edge, take $r=s$. Otherwise $sp$ is light, and by ($*$) $p$ has another neighbor $r\in F$. If $pr$ is heavy, $r$ is as required. If $pr$ is light, then $K$ is also the fort that Lemma~\ref{dtype} gives for $r$, so $r$ sees exactly two vertices of $K$, one of them $p$. If the other is not $b$, both are white and $r$ is as required. If it is $b$, rule (M) applies to $s,r$ and $p,b$, a contradiction.\end{proof}

\begin{lemma}[two picks at once]\label{dpair} Let $F$ be bad, $s\in F$, $K$ as in Lemma~\ref{dtype}, and let $K$ be bad too. Then there are $a\in F$ and $b\in K$ such that neither can force in any choice with $c(F)=a$ and $c(K)=b$.\end{lemma}
\begin{proof} The edge $st$ is light, so by Lemma~\ref{dtype} $t$ sees exactly $s$ and one other vertex $v$ in $F$, and $\ell(t)\subseteq F$. If $su$ and $tv$ are heavy, take $a=s$ and $b=t$. Otherwise, by symmetry, let $su$ be light. Then $u$ sees exactly $s$ and one other vertex $w$ in $F$, and $\ell(u)\subseteq F$. If $v=w$, rule (M) applies to $t,u$ and $s,v$. Let $v\ne w$. If $tv$ and $uw$ are heavy, then $\ell(t)=\ell(u)=\{s\}$ and (L) applies. So by symmetry let $tv$ be light. Take $a=v$ and $b=u$. By Lemma~\ref{dtype}, $v$ sees two vertices of $K$. Neither is $u$, because $u$ sees only $s$ and $w$ in $F$. So $v$ has two white neighbors. And $u$ has the two white neighbors $s$ and $w$.\end{proof}

\begin{proof}[Proof of Theorem \ref{disjoint}] Consider sets $\mathcal A$ of minimal forts with fixed picks such that no pick in $\mathcal A$ can force, whatever the other picks are. The empty set is such a set. Let $\mathcal A$ be one of maximal size. If a minimal fort $F\notin\mathcal A$ is not bad, some $s\in F$ never forces, and $F$ can be added with pick $s$. So all minimal forts outside $\mathcal A$ are bad. If there is one, call it $F$ and take $K$ from Lemma~\ref{dtype}. If $K\in\mathcal A$, Lemma~\ref{settle} lets us add $F$. If $K\notin\mathcal A$, then $K$ is bad and Lemma~\ref{dpair} lets us add $F$ and $K$. Both contradict maximality. So $\mathcal A$ contains all minimal forts, and we have a choice in which no picked vertex can force.\end{proof}

\section{At most three minimal forts}\label{three}
We prove Theorem~\ref{few} for graphs with light and heavy edges.
\begin{lemma}\label{two} If $m\le1$, then $n\le3$. If $m\le2$, then $n\le6$.\end{lemma}
\begin{proof} If the minimal forts are pairwise disjoint, use Theorem~\ref{disjoint}. Otherwise there are exactly two, $F\ne K$, and they share a vertex $x$. Every minimal fort contains $x$, so $\{x\}$ wins. Suppose $n\ge7$. We follow the forces. At each stage the last blue vertex $a$ lies in $F\cap K$, it is $x$ or was forced by its only earlier neighbor, and $F$ and $K$ agree on the blue vertices. Let $a$ force $t$. Then $a$ is a leaf, or it has exactly two neighbors, both by light edges. If $t$ were in $F$ or $K$, then by Lemma~\ref{local}(b) or (c) there would be a graph with $n-2\ge5$ vertices and at most one minimal fort, a contradiction. So $t\notin F\cup K$. By ($*$) $t$ has a further neighbor in $F$ and one in $K$. Both are still white, and $t$ is the only blue vertex that can force. So they are the same vertex, the next $a$. When all vertices are blue, $F=K$, a contradiction.\end{proof}
From now on let $G$ be a core with $m\le3$ and suppose $n\ge10$. Let $B$ be its 2-connected part. We collect some facts.
\begin{enumerate}[label=(F\arabic*)]
\item\label{f1} $|B|\ge5$, since $n\le2|B|$. So there are no nonempty $X\subseteq B$ with $|X|\le3$ and $c\in B\setminus X$ such that $c$ is the only vertex of $B\setminus X$ with a neighbor in $X$.
\item\label{f2} If $s$ has exactly two neighbors $p,q$, both by light edges, then no minimal fort contains $s$ and one of $p,q$. Otherwise contraction gives $n-2\ge8$ vertices and $m\le2$, against Lemma~\ref{two}.
\item\label{f3} If $s$ is as in \ref{f2}, then no other vertex has exactly the neighbors $p,q$, by edges of any weight. Otherwise Corollary~\ref{twins} gives $n-3\ge7$ vertices and $m\le2$.
\item\label{f4} A vertex in a minimal fort carries no leaf. Every minimal fort contains a vertex of $B$: if a leaf at $h$ is in $F$, then $h\notin F$ has another neighbor in $F$ by ($*$), which is not a leaf.
\item\label{f5} For every vertex $u$ some minimal fort avoids $u$. If $u\in B$, then $V\setminus\{u\}$ is a fort. If $u$ is a leaf at $h$, then $V\setminus\{u,h\}$ is one.
\end{enumerate}
By \ref{f5}, if a vertex $u$ lies in two minimal forts $F_1$ and $F_2$, then there is exactly one further minimal fort $F_3$, and it avoids $u$. We then write $(u;F_1,F_2,F_3)$. Every set that contains $u$ and a vertex of $F_3$ wins.
\begin{lemma}[hub]\label{hub} Let $c\in B$ and let $F_3$ be a minimal fort with $c\notin F_3$. Let $e=c$, or let $e\notin F_3$ be the leaf at $c$. Suppose that every minimal fort other than $F_3$ contains $e$. Then some $w\in F_3\cap B$ is not of the following form: $w$ has exactly two neighbors, $c$ and a vertex $r$, and $wr$ is light.\end{lemma}
\begin{proof} Suppose that all $w\in F_3\cap B$ have this form. Take one, with $r$ as above. Then $r\in B$. If $r\in F_3$, then the neighbors of $r$ are $c$ and $w$, against \ref{f1} for $X=\{w,r\}$. So $r\notin F_3$, and $r$ has another neighbor $z\in F_3$.

Let $z\in B$. Then $z$ has exactly the neighbors $c$ and $r$, and $zr$ is light. If $wc$ or $zc$ is light, this contradicts \ref{f3}. So both are heavy. The set $E=\{e,c,w,r\}$ wins. In ($**$), $e\neq c$ and $w$ have no neighbor outside $E$, and $c$ sees $z$ by a heavy edge. So $r$ has $z$ as its only neighbor outside $E$, against \ref{f1} for $X=\{w,z,r\}$.

Let $z\notin B$. Then $z$ is the leaf at $r$. The set $E=\{e,c,z,r\}$ wins. In ($**$) only $c$ or $r$ can force, and the vertex forced is $w$. So all neighbors of $c$ in $B$ are among $r,w$, or all neighbors of $r$ in $B$ are among $c,w$. This contradicts \ref{f1} for $X=\{w,c\}$ or $X=\{w,r\}$.\end{proof}
\begin{lemma}\label{deg} Let $(u;F_1,F_2,F_3)$ with $u\in B$. Then $u$ has exactly two neighbors $a,b$, at least one of them, say $a$, by a light edge, and $F_3\cap B\subseteq\{a,b\}$.\end{lemma}
\begin{proof} Let $w\in F_3\cap B$. Apply ($**$) to $\{u,w\}$. If $u$ forces $y$, then $u$ has no neighbors besides $w$ and $y$, and $uy$ is light. If $w$ forces $y$, then $w$ has no neighbors besides $u$ and $y$, and $wy$ is light. In both cases both are neighbors, because every vertex of $B$ has two neighbors in $B$. If the second case held for all $w$, this would contradict Lemma~\ref{hub} with $e=c=u$. So $u$ has exactly two neighbors, one by a light edge. In both cases $w$ is a neighbor of $u$.\end{proof}
\begin{lemma}\label{light} In Lemma~\ref{deg} exactly one of $ua,ub$ is light.\end{lemma}
\begin{proof} Suppose both are. By \ref{f4} $F_3$ contains $a$ or $b$, and by ($*$) at $u$ it contains both. By \ref{f2} neither lies in $F_1\cup F_2$. Apply ($**$) to $\{u,a,b\}$. By symmetry let $a$ force $y$. By ($*$) at $a$, $F_1$ and $F_2$ contain a second neighbor of $a$ besides $u$, which must be $y$. So $y\in F_1\cap F_2$. As $a$ carries no leaf, $y\in B$, and so $y\notin F_3$. By ($*$) at $y$, $F_3$ contains another neighbor of $y$ besides $a$. It is not a leaf by \ref{f4}, so it is $b$. By Lemma~\ref{deg} for $y$, the neighbors of $y$ are exactly $a$ and $b$, against \ref{f3}.\end{proof}
So let $ua$ be light and $ub$ heavy.
\begin{lemma}\label{both} In this situation $a,b\in F_3$.\end{lemma}
\begin{proof} By \ref{f4}, $F_3$ contains $a$ or $b$, and if it contains $a$, then also $b$ by ($*$). So $b\in F_3$. Suppose $a\notin F_3$.

Let $y$ be a light neighbor of $b$. Then $y\ne u$, $y\in B$ by \ref{f4}, and $y\notin F_3$. By ($*$) $y$ has another neighbor $z\in F_3$. It is not in $B$, so it is the leaf at $y$. If $y\ne a$, apply ($**$) to $\{u,z,y\}$: $u$ has the two neighbors $a,b$ outside, $z$ has none, and $y$ has two neighbors in $B$, which are both outside, a contradiction. So $a$ is the only light neighbor of $b$, and there is a leaf $l\in F_3$ at $a$.

By ($**$) for $\{u,b,a\}$, one of these vertices has exactly one neighbor outside, by a light edge. It is not $u$, and not $b$, whose only light neighbor is $a$. So it is $a$, and its only neighbor outside is $l$. Then all neighbors of $u$ and $a$ in $B\setminus\{u,a\}$ are equal to $b$, against \ref{f1}.\end{proof}
\begin{proposition}\label{leaf} A vertex that lies in two minimal forts is a leaf.\end{proposition}
\begin{proof} Suppose $(u;F_1,F_2,F_3)$ with $u\in B$, and let $a,b$ be as above. By \ref{f1}, $a$ has a neighbor in $B$ besides $u,b$, and so does $b$ besides $u,a$.

\emph{Step 1: $b\notin F_1\cup F_2$.} Let $b\in F_1$. By \ref{f5} $b\notin F_2$, so $(b;F_1,F_3,F_2)$. By Lemmas \ref{deg} and \ref{light}, $b$ has exactly two neighbors, $u$ by a heavy edge and some $y$ by a light edge. By Lemma~\ref{both} for $b$, $y\in F_2$. Also $y\ne a$. So $a,u,b,y$ is a path as in Lemma~\ref{local}(d). As $a\in F_3$ and $y\in F_2$, at most one minimal fort avoids $a$ and $y$. Deleting the four vertices gives a graph with $n-4\ge6$ vertices and at most one minimal fort, against Lemma~\ref{two}. The case $b\in F_2$ is the same.

Now apply ($**$) to $\{u,a,b\}$. As $u$ has no neighbor outside, $a$ or $b$ forces a vertex $y$.

\emph{Step 2: $a\notin F_1\cup F_2$.} Let $a\in F_1$. By \ref{f5} $(a;F_1,F_3,F_2)$. So $a$ has exactly two neighbors, $u$ by a light edge and some $q$ by a heavy edge, and $q\ne b$. So $a$ does not force $y$. Hence $b$ does, and its neighbors are $u$ and $y$, since $a$ and $b$ are not adjacent. Again $a,u,b,y$ is a path as in Lemma~\ref{local}(d). Both $F_1$ and $F_3$ contain $a$, and we get a contradiction as in Step 1.

\emph{Step 3: $a$ forces $y$.} By ($*$) at $a$, $F_1$ and $F_2$ contain a neighbor of $a$ besides $u$. It is not $b$, so it is $y$. Thus $y\in F_1\cap F_2$, and $y\in B$ since $a$ carries no leaf. So $y\notin F_3$ by Lemma~\ref{deg}, and $(y;F_1,F_2,F_3)$. By Lemmas \ref{deg} and \ref{light}, $y$ has exactly two neighbors, $a$ by a light edge and some $q$ by a heavy edge. By Lemma~\ref{both} for $y$, $q\in F_3$, and so $q=b$. Now the neighbors of $u,a,y$ outside $\{u,a,y\}$ are all equal to $b$, against \ref{f1}.

\emph{Step 4: $b$ forces $y$.} Then $by$ is light, $y\in B$ and $y\notin F_3$. By ($*$) at $y$ there is $z\in F_3$ adjacent to $y$ with $z\ne b$. If $z$ is a leaf, ($**$) for $\{u,z,y\}$ gives a contradiction as in the proof of Lemma~\ref{both}. So $z=a$, and $a$ is adjacent to $y$.

We claim that every minimal fort $X$ of $G'=G-\{u,b\}$ contains $a$. Suppose $a\notin X$. If $y\notin X$, then $X$ is a fort of $G$, since $u$ and $b$ have no neighbors in $X$. If $y\in X$, then $X\cup\{b\}$ is a fort of $G$: $u$ sees $b$ by a heavy edge, $a$ sees $b$ only if it is adjacent to it, and then it sees $b$ and $y$, and $b$ has no other neighbors. In both cases we get a minimal fort of $G$ that avoids $u$ and $a$. But the only minimal fort avoiding $u$ is $F_3$, and $a\in F_3$.

So $\{a\}$ meets every minimal fort of $G'$, and by ($**$) $a$ has exactly one neighbor in $G'$, which is $y$. Now the neighbors of $u,a,b$ outside $\{u,a,b\}$ are all equal to $y$, against \ref{f1}.\end{proof}
\begin{proof}[Proof of Theorem \ref{few}] By Theorem~\ref{disjoint} and $n\ge10$, some vertex $u$ lies in two minimal forts, so $(u;F_1,F_2,F_3)$. By Proposition~\ref{leaf}, $u$ is a leaf, at a vertex $c$ that lies in no minimal fort. We verify the assumption that Lemma~\ref{hub} excludes, with $e=u$. Let $w\in F_3\cap B$ and apply ($**$) to $\{u,c,w\}$. The vertex $u$ has no neighbor outside.

Suppose that $c$ forces $z$. Then the neighbors of $c$ are among $u,w,z$. As $c$ has two neighbors in $B$, $z\in B$. By ($*$) at $c$, $F_1$ contains $w$ or $z$, and so does $F_2$. If one of them contains $w$, then $w\in B$ lies in it and in $F_3$, against Proposition~\ref{leaf}. So $z\in F_1\cap F_2$, against the same proposition.

So $w$ forces some $z$. As $u$ is adjacent only to $c$, the neighbors of $w$ are $c$ and $z$, and $wz$ is light. This holds for all $w\in F_3\cap B$, against Lemma~\ref{hub}.\end{proof}
\begin{proof}[Proof of Corollary \ref{twelve}] A counterexample with the fewest vertices is a core. By Lemma~\ref{two} and Theorem~\ref{few} it has $m\ge4$, so $n\ge3m+1\ge13$.\end{proof}

\section{Four minimal forts}\label{secfour}
We prove Theorem~\ref{four} for graphs with light and heavy edges. Let $F_1,\dots,F_4$ be the minimal forts of $G$. If they are pairwise disjoint, use Theorem~\ref{disjoint}. Otherwise some vertex lies in two of them. The \emph{type} of a vertex $v$ is the set of all $i$ with $v\in F_i$, written as a word.
\begin{lemma}\label{cases} After renaming the $F_i$, there is a set $E$ that meets all of them, of one of the following forms.
\begin{enumerate}[label=(\arabic*)]
\item $E=\{u\}$, where $u$ has type $1234$.
\item $E=\{u,w\}$, where $u$ has type $123$ and $w\in F_4$. No vertex has type $1234$.
\item $E=\{u,w\}$, where $u$ has type $12$ and $w$ has type $34$. All types have at most two elements.
\item $E=\{u,v,w\}$, where $u$ has type $12$, $v\in F_3$ and $w\in F_4$. All types have at most two elements, and those with two elements are among $12,13,14$.
\item $E=\{u,v,w\}$ as in (4), but the types with two elements are among $12,13,23$.
\end{enumerate}\end{lemma}
\begin{proof} If some type has three or four elements, we are in (1) or (2). Otherwise let $12$ occur. If two disjoint types with two elements occur, we are in (3) after renaming. Otherwise any two types with two elements share an element. So they all contain a common element, or they lie in a set of three elements. After renaming, $12$ still occurs, and we are in (4) or (5).\end{proof}
Color $E$ blue. By ($**$) all vertices are forced. The number of blue vertices with white neighbors never increases during forcing, since the forced vertex takes the place of the forcing one. So it is at most three at all times. We reveal the graph along this process and store only the following data. Call the blue vertices with white neighbors \emph{open}, and the other blue vertices \emph{closed}. Weights are capped at 2.
\begin{itemize}
\item For each open vertex, its type, its total weight to the white vertices, and its weight into the blue part of each $F_i$.
\item For each set $S$ of blue vertices such that no closed vertex outside $S$ has weight 1 into $S$: which open vertices lie in $S$, the weights of the other open vertices into $S$, whether $S\ne\varnothing$, and the set of all $i$ such that $S$ contains the blue part of $F_i$.
\end{itemize}
We call these data a \emph{state}. There are finitely many states. Suppose that an open vertex $x$ with weight 1 to the white vertices forces $y$. Then the new state is determined by the old one together with the type of $y$, the weights of the edges from $y$ to the open vertices, and the new weights of $y$ and the open vertices to the white vertices. So we can list all possible new states. We discard a possibility only if it contradicts the choice of the $F_i$, in one of two ways.
\begin{enumerate}[label=(\roman*)]
\item Some closed vertex outside $F_i$ has weight 1 into the blue part of $F_i$. As a closed vertex has no white neighbors, $F_i$ would not be a fort.
\item For one of the sets $S$ above, the state shows that $S$ is a fort of $G$, or that $S$ together with all white vertices is a fort of $G$, and $S$ contains the blue part of no $F_i$. This fort would contain none of the $F_i$, although every fort contains a minimal one.
\end{enumerate}
In (ii), $S$ is a fort if it is nonempty, contains no open vertex, and no open vertex has weight 1 into it. The union of $S$ and the white vertices is a fort if some vertex is open and every open vertex outside $S$ has weight 2 to the white vertices or a neighbor in $S$. In all other cases nothing is concluded.
\begin{lemma}[finite check]\label{check} For each of the five cases of Lemma~\ref{cases} there is a finite list of pairs $(X,\ell)$ of a state $X$ and a number $\ell\le13$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item Every state that can arise from the coloring of $E$ is represented in the list with $\ell=|E|$.
\item If $(X,\ell)$ is in the list and some open vertex of $X$ has weight 1 to the white vertices, then there is such a vertex for which every possibility is discarded or leads to a state that is represented in the list with the number $\min(\ell+1,13)$.
\item If $(X,13)$ is in the list, then $X$ has an open vertex.
\end{enumerate}
Here a state is \emph{represented} by $X$ if it agrees with $X$ up to renaming the open vertices and the $F_i$, except that $X$ may lack some of the sets $S$. More precisely, the data that $X$ records for sets $S$ form a subset of those of the represented state. So whenever (ii) discards a possibility on the basis of $X$, it also discards the possibility for the represented state.\end{lemma}
\begin{proof} By computer. The program generates the lists and then checks (a)--(c). The correctness of the generation is not needed.\end{proof}
\begin{proof}[Proof of Theorem~\ref{four}] By induction on the number of white vertices, the state at each time of the forcing process is represented in the list with the number $\min(k,13)$, where $k$ is the number of blue vertices. At the end no vertex is open. By (c) the number is then at most 12, so $n\le12$.\end{proof}
\begin{proof}[Proof of Corollary~\ref{fifteen}] A counterexample with the fewest vertices has $m\ge4$ by Corollary~\ref{twelve}, and $n\ge3m+1\ge13$. By Theorem~\ref{four}, $m\ne4$. So $m\ge5$ and $n\ge16$.\end{proof}
Theorem~\ref{four} does not use the reductions of the earlier sections. A separate program in C++ follows the same process. In case (4) it needs about $1.8$ million states, and the largest graph that it completes in this case has eleven vertices.

\section{Graphs without a \texorpdfstring{$K_4$}{K4} minor}\label{sec:tw}
A graph has no $K_4$ minor if and only if its treewidth is at most two. Forests, cacti, outerplanar graphs and series-parallel graphs are examples. In this section all graphs are ordinary.
\begin{theorem}[computer-assisted]\label{th:tw} Every graph without a $K_4$ minor satisfies $n\le3m$.\end{theorem}
The idea is that such graphs are built from edges by gluing at two vertices, and that the parts of minimal forts inside a glued piece have only finitely many types. This reduces the theorem to a finite check, although the graphs are arbitrarily large.

\subsection*{Pieces}
Suppose that the theorem fails, and let $G$ be a counterexample with the fewest vertices. The class is closed under induced subgraphs, so $G$ is a core by Theorem~\ref{core}. It consists of a 2-connected graph $B$ and at most one leaf at each vertex of $B$. A \emph{piece} is a graph with two distinguished vertices, its \emph{ends}, obtained from single edges (whose two vertices are the ends) by the following operations.
\begin{itemize}
\item \emph{Parallel}: $Q_1\parallel Q_2$ arises by identifying the ends of $Q_1$ with those of $Q_2$. The ends may be adjacent in at most one of them.
\item \emph{Series}: identify the second end of $Q_1$ with the first end of $Q_2$, and either attach a leaf to this vertex or not. The ends are the two other ends.
\end{itemize}
By Duffin's theorem~\cite{duffin}, $B$ arises in this way without leaves, with the two vertices of any chosen edge as the ends, and the last operation is parallel. So $G$ arises from some $Q_1\parallel Q_2$ by attaching at most one leaf at each end. For a piece $Q$ write $\nu(Q)$ for the number of its vertices that are not ends. Write $Q^*$ for the piece $Q$ with its ends exchanged, and $S_j(Q_1,Q_2)$ for the series product with $j\in\{0,1\}$ leaves at the common vertex. For a pattern $L=(\ell_x,\ell_y)\in\{0,1\}^2$ let $(Q\parallel R)_L$ be the graph that arises from $Q\parallel R$ by attaching $\ell_x$ and $\ell_y$ leaves at the ends.

Let $Q$ be a piece in the construction of $Q_1$ or of $Q_2$, where $G=(Q_1\parallel Q_2)_L$. Then $G=(Q\parallel R)_{L'}$ for some piece $R$, the \emph{rest} of $Q$, and some $L'$. To see this, go down the construction. For $Q=Q_1$ the rest is $Q_2$. Suppose that $Q$ has the rest $R$ and the pattern $(\ell_x,\ell_y)$. If $Q=A\parallel B$, then $A$ has the rest $B\parallel R$ with the same pattern. If $Q=S_j(A,B)$ with the common vertex $z$, then
\begin{equation}\label{eq:rests}
 \text{$A$ has the rest $S_{\ell_y}(R,B^*)$ with $(\ell_x,j)$,\qquad $B$ has the rest $S_{\ell_x}(A^*,R)$ with $(j,\ell_y)$.}
\end{equation}
The leaf at the end that becomes an inner vertex is now attached in the series product.

\subsection*{Types}
Let $F$ be a fort of $(Q\parallel R)_L$. Its \emph{trace} on $Q$ consists of the set $W$ of its vertices in $Q$ that are not ends and of the information which ends lie in $F$. The \emph{description} of a trace says for each end whether it is in $F$ and, if not, whether it sees 0, 1 or at least 2 vertices of $F$ in $Q$. The \emph{type} of a trace consists of its description, the information whether $W=\varnothing$, and the set of all descriptions of traces contained in it, each with the information whether the smaller trace has $W'=\varnothing$ and whether it has $W'=W$. Only traces that satisfy the fort condition at all vertices of $Q$ other than the ends are considered. The type of a trace on a glued piece is determined by the types on the two parts. Whether $F$ is a minimal fort is determined by the types of its traces on $Q$ and $R$, and by $L$ and the leaves in $F$.

Some traces are treated separately. Let $g_Q$ be the number of minimal forts of $Q$ that contain no end and have no neighbor at an end. Their traces have the description $(0,0)$, and they are minimal forts for every rest $R$. The empty trace is kept as a type of its own. A trace that properly contains a nonempty trace with description $(0,0)$ or, if its own set $W$ is nonempty, a nonempty smaller trace with the same description, never belongs to a minimal fort and is omitted. If among the smaller traces with a given description there is one that is nonempty and proper, then only this one is kept in the type, since it is the most restrictive for the minimality test. These rules need not find all traces that are irrelevant.

We work in a closed set of $14\,519$ types. It is generated from the types of an edge by the two operations, where for convenience we also allow formal parallel products of two pieces with adjacent ends. (In these the edge counts twice.) Only $12\,434$ of the types arise from simple graphs. The construction of $G$ uses only permitted products.

For types $t$ and $u$ let $c_L(t,u)$ be the number of minimal forts of $(Q\parallel R)_L$ with traces of types $t$ on $Q$ and $u$ on $R$, for given traces. It is 0 or 1. For given traces, the leaves in a minimal fort are determined. An end in $F$ forces its leaf into $F$. For an end $v\notin F$ the leaf is forbidden if $v$ sees no other vertex of $F$, forced if it sees exactly one, and superfluous if it sees at least two. Call $t$ and $t'$ equivalent if $c_L(t,u)=c_L(t',u)$ for all $u$ and $L$. There are 141 classes with $c_L\ne0$ for some $L$ and $u$. Types for which $c_L$ vanishes identically are dropped. Suppose that three pieces are glued together. The number of minimal forts with given types of traces on the three pieces does not depend on which two pieces are glued first. If we glue the second and the third piece first, we see that this number depends only on the class of the first type, and similarly for the others. So replacing a trace by an equivalent one does not change the total, whatever is glued to the piece later. Hence we can compute recursively, with one representative for each class, a vector $N_Q$ of class multiplicities and a number $g_Q$ such that
\begin{equation}\label{eq:tw}
 m\bigl((Q\parallel R)_L\bigr)=g_Q+g_R+\sum_{t,u}N_Q(t)\,N_R(u)\,c_L(t,u)
\end{equation}
for all pieces $Q,R$ that can be glued. The type of the empty trace without ends forms a class of its own, and it has multiplicity 1 in every piece. The vector of a glued piece is bilinear in those of the parts. The number $g$ of a glued piece is the sum of those of the parts and a bilinear term, which counts the outputs of the operation, applied to the chosen representatives, that have description $(0,0)$ and a nonempty set $W$. The vector and $g_Q$ separately can depend on the representatives and on the order of the operations. For example, a trace can be counted in $g_Q$ or in $N_Q$ with the same effect. Only the total in \eqref{eq:tw} is invariant, and only this is used. Exchanging the ends permutes the classes. We write $N^*$ for the permuted vector and $X^*$ for the corresponding virtual piece below.

\subsection*{The finite check}
A \emph{virtual piece} $X$ consists of a vector $N_X$ of multiplicities, integers $\pi_X$ and $\nu_X$, and a bit $\varepsilon_X\in\{0,1\}$. A piece $Q$ is regarded as a virtual piece with $\pi_Q=3g_Q-\nu(Q)$, $\nu_Q=\nu(Q)$, and $\varepsilon_Q=1$ if and only if its ends are adjacent. Gluing virtual pieces is defined by the same formulas as for pieces. So $\pi$ and $\nu$ are added, a series product with $j$ leaves adds $1+j$ to $\nu$ and subtracts it from $\pi$, and three times the bilinear term for $g$ is added to $\pi$. We have $\varepsilon=0$ for series products and $\varepsilon=\max(\varepsilon_1,\varepsilon_2)$ for parallel products, which require $\varepsilon_1+\varepsilon_2\le1$. All multiplicities are nonnegative integers, and the empty trace has multiplicity 1 in every virtual piece. A \emph{pattern} is a set $\sigma$ of classes with a bit $\varepsilon_\sigma$. A virtual piece $X$ \emph{contains} $\sigma$ if $N_X\ge1$ on $\sigma$ and $\varepsilon_\sigma\le\varepsilon_X$. Let $\mathcal S$ be a list of patterns. We call a virtual piece \emph{admissible} if it contains a pattern of $\mathcal S$. We say that $Q$ is \emph{covered} by $X$ if $\nu_X\le\nu_Q$, $\varepsilon_X\le\varepsilon_Q$, and
\begin{equation}\label{eq:cover}
 \pi_Q+3\sum_{t,u}N_Q(t)N_R(u)c_L(t,u)\ \ge\ \pi_X+3\sum_{t,u}N_X(t)N_R(u)c_L(t,u)
\end{equation}
for all $L$ and all admissible virtual pieces $R$ with $\varepsilon_Q+\varepsilon_R\le1$.

\begin{lemma}[finite check]\label{twcheck} There are a list $\mathcal S$ of 1138 patterns as above, a list $\mathcal L$ of $1138+1760$ virtual pieces and a list $\mathcal G$ of 228 graphs with two ends and at most three other vertices, which have no $K_4$ minor even after joining the ends, with the following properties. (The types of all traces on the graphs in $\mathcal G$ are among the $14\,519$ types. So \eqref{eq:tw} and \eqref{eq:cover} are defined for these graphs too.)
\begin{enumerate}[label=(\alph*)]
\item An edge is admissible, all members of $\mathcal L$ are admissible, and gluing two admissible virtual pieces gives an admissible one. Moreover, $S_0(U^*,V)$ and $S_1(U^*,V)$ are admissible for all admissible $U,V$.
\item $\mathcal L$ contains the virtual piece of a single edge, with $\pi=\nu=0$. If $X$ is obtained by gluing two members of $\mathcal L$, then $X$ is covered by a member of $\mathcal L$, or by some $H\in\mathcal G$ with $\nu_H<\nu_X$.
\item If $X\parallel Y$ is defined for $X,Y\in\mathcal L$, then for every $L$ $\pi_X+\pi_Y+3\sum_{t,u}N_X(t)N_Y(u)c_L(t,u)$ is at least $2$ plus the number of leaves in $L$.
\end{enumerate}\end{lemma}
\begin{proof} By computer. In (a) it suffices to glue the patterns themselves, since the formulas have nonnegative coefficients. For the last statement in (a) these are $2\cdot1138^2=2\,590\,088$ products. To show that $Q$ is covered by $X$, put $d_L(u)=\sum_t(N_Q(t)-N_X(t))\,c_L(t,u)$. It suffices that $d_L(u)\ge0$ for all $L$ and all classes $u$, and that $\pi_Q+3\sum_{u\in\sigma}d_L(u)\ge\pi_X$ for all $L$ and all $\sigma\in\mathcal S$ with $\varepsilon_Q+\varepsilon_\sigma\le1$. These are finitely many inequalities.

The first 1138 members of $\mathcal L$ have the patterns of $\mathcal S$ as vectors, with $\pi=2$ and $\nu=4$. For two of them, (b) follows from (a), since $2+2-2\ge2$, and (c) holds since $2+2\ge2+2$. The remaining $17\,683\,750$ gluings are checked one by one. In these cases the inequality in (c) is even strict.\end{proof}
The last statement in (a) is not a consequence of the first. The list $\mathcal S$ is not closed under exchanging the ends, and $X^*$ can fail to be admissible for an admissible $X$. This happens for 126 of the 1138 patterns. The corresponding statement for $S_j(U,V^*)$ is false in general. The order of the substitutions in the following proof takes this into account.
\begin{proof}[Proof of Theorem~\ref{th:tw}] For virtual pieces $Q,R$ and a pattern $L$ with $|L|$ leaves put
\[
 D_L(Q,R)=\pi_Q+\pi_R+3\sum_{t,u}N_Q(t)N_R(u)c_L(t,u)-2-|L|.
\]
If $Q$ and $R$ are pieces, then $D_L(Q,R)=3m-n$ for the graph $(Q\parallel R)_L$, by \eqref{eq:tw}. In \eqref{eq:cover} we compare $D_L(Q,R)$ and $D_L(X,R)$. If three pieces are glued together, then $D$ does not depend on which two are glued first, if the leaves are moved as in \eqref{eq:rests}. This remains true if some of them are virtual. The counts agree by the invariance of the total, applied to every triple of classes, and by linearity. The numbers of inner vertices and leaves agree, since each vertex is counted once.

We show by induction that every piece $Q$ in the construction of $Q_1$ and $Q_2$, where $G=(Q_1\parallel Q_2)_L$ is the smallest counterexample, is covered by a member of $\mathcal L$. This holds for an edge. Let $Q$ arise by gluing $A$ and $B$, which are covered by $X_1,X_2\in\mathcal L$. Let $X$ be obtained by gluing $X_1$ and $X_2$ in the same way. We claim that $Q$ is covered by $X$. The conditions on $\nu$ and $\varepsilon$ are clear. Let $R$ be an admissible virtual piece with $\varepsilon_Q+\varepsilon_R\le1$.

If $Q=A\parallel B$, we first replace $A$ by $X_1$, with the rest $B\parallel R$, and then $B$ by $X_2$, with the rest $X_1\parallel R$. Pieces are admissible by (a) and induction, and so are both rests.

Let $Q=S_j(A,B)$ and $L=(\ell_x,\ell_y)$. We first replace $A$ by $X_1$. Here the rest is $S_{\ell_y}(R,B^*)$, where $B^*$ is the piece $B$ with its ends exchanged, computed from its own construction in reverse order. Since $B^*$ is a piece, it is admissible by (a), and so is the rest. Then we replace $B$ by $X_2$, with the rest $S_{\ell_x}(X_1^*,R)$. This is admissible by the last statement in (a). The patterns are those in \eqref{eq:rests}, and both rests have $\varepsilon=0$. In the first step we also use that computing $B^*$ in reverse order gives the same totals as exchanging the ends in the result for $B$. This holds since the number of minimal forts with given types of traces on three pieces does not change if all three are reversed.

In both cases $D_L(Q,R)\ge D_L(X,R)$. This proves the claim.

By (b), $X$ and hence $Q$ is covered by a member of $\mathcal L$, as desired, or by some $H\in\mathcal G$ with $\nu(H)<\nu_X\le\nu(Q)$. In the second case let $G=(Q\parallel R)_L$, where $R$ is the rest of $Q$, and $G'=(H\parallel R)_L$. The graph $G'$ is simple and has no $K_4$ minor, since it arises from two graphs without $K_4$ minors in which the ends are or can be made adjacent. It has fewer vertices than $G$. By \eqref{eq:tw} and \eqref{eq:cover}, $3m(G')-n(G')\le3m(G)-n(G)<0$. This contradicts the choice of $G$.

Finally, $Q_1$ and $Q_2$ are covered by members of $\mathcal L$. We replace $Q_1$, with the rest $Q_2$, and then $Q_2$. By (c) we get $3m(G)-n(G)\ge0$, a contradiction.\end{proof}

\subsection*{The finite conditions}
The proof uses the following finite conditions, all of which are verified by the program.
\begin{enumerate}[label=(\roman*)]
\item The $14\,519$ types contain the types of an edge and are closed under both operations and under exchanging the ends. Equivalent types have equal rows $c_L$ for all four $L$, and $c_L(t,u)$ is symmetric for all four $L$.
\item For all triples of classes and all positions of the leaves, the total does not depend on which two of the three are glued first.
\item For all triples of classes and all positions of the leaves, the total does not change if the ends are exchanged throughout.
\item The patterns have entries 0 and 1 only, and all lists satisfy the formal requirements (entries in range, nonnegative multiplicities, simple graphs in $\mathcal G$ without a $K_4$ minor after joining the ends).
\item Lemma~\ref{twcheck}(a), including the products $S_j(U^*,V)$.
\item Lemma~\ref{twcheck}(b) and (c), through the inequalities in its proof.
\end{enumerate}
The lists were found by a search and then verified by a second program with separate code, which recomputes the types, the classes and all counts and reads only the lists. A third checker with a separate implementation confirmed (i), (ii), (iv), (v) and (vi). Formula \eqref{eq:tw} was compared with a direct enumeration of the minimal forts for several thousand random graphs with at most twelve vertices.

\subsection*{A simpler certificate, verified in Lean}
The formal proof of Theorem~\ref{th:tw} uses a variant with a simpler argument and a larger list. It needs neither cores nor Duffin's theorem, and no leaves. The pieces are generated by the two operations, without leaves, from a single edge and from the piece with two nonadjacent ends and no other vertex. Every graph with at least two vertices and without a $K_4$ minor is such a piece. Indeed, it can be reduced to two vertices by repeatedly deleting a vertex with at most two neighbors and joining these. Such a vertex exists, since a graph of minimum degree at least three has a $K_4$ minor by a theorem of Dirac~\cite{dirac}. Reversing the reduction gives the construction. A leaf arises by a series product with the piece without edges.

There are now $2512$ types, after a stronger simplification: seeing at least two vertices of $F$ at an end is at least as good for every test as seeing none or one. They form 141 classes. Minimal forts with description $(0,0)$ are treated as an ordinary class, so no numbers $g_Q$ are needed, and $m(Q)=\sum_{t,u}N_Q(t)N_E(u)c(t,u)$ for the piece $E$ without edges. The list $\mathcal S$ of $822$ patterns is closed under exchanging the ends, in the sense that $\sigma^*$ is admissible for every $\sigma\in\mathcal S$. Hence $X^*$ is admissible whenever $X$ is, and the distinction in the proof above disappears. The list $\mathcal L$ has $822+3888$ members, there are 210 small pieces with at most three inner vertices, and $32\,908\,275$ products are checked.

In the induction we show that every piece $Q$ is covered by a member of $\mathcal L$, using strong induction on the number of inner vertices and then on the construction. If a product is covered by a small piece $H$ with $\nu_H<\nu_Q$, then $H$ itself is covered by a member of $\mathcal L$ by induction, and covering is transitive. So no smallest counterexample is needed. At the end, $3m(Q)-\nu(Q)\ge2$ holds for all members of $\mathcal L$, and hence for all pieces.

\subsection*{Larger treewidth}
The method applies to graphs of treewidth at most $k$ for every fixed $k$. If the conjecture is true for treewidth $k$, a finite certificate exists and can be found by an algorithm (Theorem~\ref{th:decide}). However, the number of types grows quickly with $k$. The bound $n\le3m$ for all graphs does not follow from this method, since each value of $k$ needs a separate check.

\section{Graphs without a \texorpdfstring{$W_4$}{W4} minor}\label{sec:w4}
Let $W_4$ be the wheel with four spokes, that is, a 4-cycle and a further vertex joined to all of it. This section extends Theorem~\ref{th:tw}, since $W_4$ contains $K_4$ as a minor.
\begin{theorem}[computer-assisted]\label{th:w4} Every graph without a $W_4$ minor satisfies $n\le3m$.\end{theorem}
Unlike Theorem~\ref{th:tw}, this theorem is not formalized. The finite computation was run twice, with different repairs of an earlier gap and different search trees, but both runs share the code that compares two pieces. We give the reduction to the computation and then say what was checked independently.

\subsection*{Construction and classes}
By Tutte's wheel theorem and its strengthening for non-wheel graphs~\cite{tutte,ding}, $K_4$ is the only 3-connected graph without a $W_4$ minor. We use pieces with two ends $x,y$ as in Section~\ref{sec:tw}, without leaves. Let $N$ be the piece with two nonadjacent ends and no other vertex, and $E$ a single edge. By the decomposition into 3-connected components, every graph with at least two vertices and without a $W_4$ minor is a piece that arises from $N$ and $E$ by parallel composition (not both with adjacent ends), series composition, and the \emph{$K_4$ join}. The latter takes five pieces, places them on the pairs $xz,yz,wz,xw,yw$ and has the ends $x,y$. For clarity, root the decomposition of a 2-connected block at an edge. A cycle in the decomposition gives a path in series opposite its parent edge, a parallel node gives a parallel composition, and a $K_4$ node gives the five indicated slots opposite its parent edge. Each 3-connected skeleton is a minor, since a virtual edge can be realized by contracting a path through the opposite side. Restore the root edge at the end. Equivalently, one can split along a separating pair and add the edge of that pair on both sides, reserving it for the subsequent substitution. A block can be attached at one vertex by choosing an incident edge for the root and composing the resulting piece in series with $N$ to give an isolated second end. This permits a parallel attachment at an end of any edge of the host construction. Isolated vertices and disconnected components can likewise be inserted using $N$.

Traces of forts in a piece have finitely many types, as before. We merge types that behave equally in every rest. We use 140 live class labels for the three operations, with an additional discarded class for traces that never contribute. The response comparisons can be tested without assuming that every formal type is realizable. Fix the top description of the rest, the empty-interior flag and the end-edge bit. Include the empty and full subtraces, and test this base record set and each extension by a single individually permissible record. Indeed, the actual record set is a union of these test sets, and a proper nonempty subfort is witnessed by just one record from each side. Acceptance against the actual type is therefore the conjunction of the test responses. A record may drop selected ends and cannot increase counts at an originally unselected end. An empty interior leaves just the end-edge contribution, and an unchanged interior fixes the count after restoring any lost end-edge contribution and capping at two. Subtraces that drop an end must still pass the interior tests, even when the selected interior is empty. The supplementary checker uses 186 test descriptions. Two simplifications are made. A minimal fort inside $Q$ that no end sees counts once for every rest. It is removed from the vector and contributes 3 to the value. The empty trace occurs exactly once in every piece and every rest. So a piece $Q$ is described by a vector $v_Q\in\mathbb N^{140}$, its size $\nu_Q$ (the number of vertices that are not ends), the information whether the ends are adjacent, and its value $\pi_Q=3g_Q-\nu_Q$, where $g_Q$ is the number of removed forts. If $R$ is a rest, then
\[ D(Q,R)=\pi_Q+3\langle v_Q,v_R\rangle \]
with a fixed bilinear form that has nonnegative coefficients, and $D(Q,R)$ is $3m-\nu_Q$ for the glued graph, without the forts inside $R$. The vector of a composition is multilinear in the vectors of its parts, with nonnegative coefficients. A \emph{virtual piece} consists of such data. We use nonnegative integral coordinates, with the empty coordinate exactly one, also for the exterior vectors in the covering test. As in Section~\ref{sec:tw}, normalization transfers contributions into the value without changing the score after gluing.

Each piece contains one of 372 \emph{patterns} (sets of classes with an edge flag). The property holds for $N$ and $E$ and is preserved by each operation. In particular every list member used below contains a pattern. The computation also gives the family $J$ of the 223 minimal supports of $K_4$ joins.

\subsection*{Covering}
A set $\mathcal T$ of virtual pieces \emph{covers} $Q$ if for every exterior vector $R$ that contains a pattern compatible with the edges there is $X\in\mathcal T$ with $\nu_X\le\nu_Q$ and $D(X,R)\le D(Q,R)$, where $X$ may have an edge between its ends only if $Q$ has one. The member $X$ may depend on $R$. Covering is transitive. If one part of a composition is replaced by the members of a set covering it, then the results cover the composition, because for fixed $R$ the rest of this part is fixed and contains a pattern.

Let $\mathcal L$ be the computed list of 1659 virtual pieces, and $\mathcal H$ a list of 210 pieces without $K_4$ joins that have at most three inner vertices.
\begin{lemma}[computer-assisted]\label{lem:w4}
\begin{enumerate}[label=(\alph*)]
\item $N$ and $E$ are covered by $\mathcal L$.
\item Every parallel or series composition of two members of $\mathcal L$ is covered by $\mathcal L$ and the members of $\mathcal H$ of strictly smaller size.
\item The same holds for the $K_4$ join of any five members of $\mathcal L$.
\item $D(X,N)\ge2$ for every $X\in\mathcal L$.
\end{enumerate}
\end{lemma}
\begin{proof}[Proof of Theorem \ref{th:w4} from the lemma]
We show that $\mathcal L$ covers every piece $Q$, by induction on $\nu_Q$ and then on the construction. By induction $\mathcal L$ covers the parts of $Q$. Replace them one after another by members of $\mathcal L$ and use (b) or (c). If a member $H$ of $\mathcal H$ occurs, it is an actual piece with $\nu_H<\nu_Q$, so $\mathcal L$ covers it. A graph with $n\ge2$ vertices is a piece $Q$ with the rest $N$, and $\nu_Q=n-2$. By (d), $3m-n=D(Q,N)-2\ge0$. For $n=1$ we have $m=1$, and for $n=0$ there is nothing to show.
\end{proof}

\subsection*{The $K_4$ joins}
Parts (a), (b) and (d) are direct finite checks. Part (c) concerns about $10^{16}$ joins, and it is reduced as follows. Joins that use $N$ in one of the five places are series-parallel and follow from (b). In the other cases the rest of each of the five parts is itself a $K_4$ join, so it contains a member of $J$. Relative to such rests, $\mathcal L$ is covered by a set of 314 of its members and smaller members of $\mathcal H$. This reduction is local to the five slots. No other input supplies the same edge, so an input edge bit cannot create a duplicate there. At each replacement the other slots still contain patterns. If a smaller actual piece occurs, first cover it by induction on size. Thus in the inductive proof it suffices to treat the joins of the 314 remaining members.

A set $M$ of members is replaced by a \emph{stand-in}. Its vector $v$ is the componentwise minimum, its size is the least size, and its value is
\[ \min_{X\in M}\Bigl(\pi_X+3\min_{r\in J}\langle v_X-v,r\rangle\Bigr). \]
It covers every member of $M$ relative to rests that contain a member of $J$. This improved value may be used only as long as the other four places and the exterior contain patterns. So we first replace the places whose stand-in contains a pattern, then at most one more place, and for the remaining places only the least original value of the members is used. If the join of five stand-ins is covered with this value, then all joins of their members are covered. The search arranges the 314 members in a binary tree, starts with five times the root and splits one of the sets whenever a block is not covered. For the second test, write each input as $v_i+h_i$, where $v_i$ is the minimum and $h_i\ge0$. At fixed exterior, the multilinear count is bounded below by the constant term and the five terms linear in one $h_i$, since every omitted term is nonnegative. Minimize each linear contribution together with that member's original value, without adding any of the preceding stand-in gains. The run ended after $8\,816\,859$ blocks without an uncovered join.

\subsection*{What was checked}
A separate implementation checked the two-end responses and all $4\,092\,936$ series and parallel products in (b). Recomputing the patterns and $J$ with the original closure program reproduced the supplied lists. A second run of (c) used a different search tree and a separate implementation of the restriction on the improved values. It visited $8\,927\,371$ blocks and found no uncovered join. Both runs share the three-ended table construction and the comparison routine. A check on 4000 random $K_4$ joins with at most 15 vertices agreed with direct enumeration of minimal forts. These random tests are supplementary. An independent program for the three-ended tables and the comparison of joins does not exist yet, so part (c) of Lemma~\ref{lem:w4} rests on this shared code.
\section{Replacing parts of a graph}\label{sec:repl}
The method of the last two sections can be stated for any number of boundary vertices. All statements here hold with any integer $c\ge1$ in place of 3. Write $\dd(G)=c\,m(G)-n(G)$.

Fix a set $S$ of $k$ labelled vertices. A \emph{part} $C$ consists of a finite set of vertices disjoint from $S$, also denoted by $C$, and edges with at least one end in $C$ and the other in $C\cup S$. A \emph{rest} $R$ is a graph whose vertex set contains $S$. Then $C\cup R$ is a graph with $n(C\cup R)=|C|+|R|$. A \emph{selection} is a pair $(A,U)$ with $A\subseteq S$ and $U\subseteq C$ such that no vertex of $C\setminus U$ has exactly one neighbor in $A\cup U$. Its \emph{type} consists of $A$, the information whether $U=\varnothing$, the numbers $\min(2,|N(s)\cap U|)$ for $s\in S$, and the set of all records
\[ (B,[V=\varnothing],[V=U],(\min(2,|N(s)\cap V|))_{s\in S}) \]
of selections $(B,V)$ with $V\subseteq U$. For fixed $k$ there are finitely many types. Let $x_t(C)$ be the number of selections of type $t$.

\begin{lemma}\label{lem:glue} There are numbers $y_t(R)\in\mathbb N$ with $m(C\cup R)=\sum_tx_t(C)y_t(R)$ for all parts $C$ and rests $R$.\end{lemma}
\begin{proof} Let $P\subseteq V(R)$ and $U\subseteq C$. The test at a vertex of $C$ is the condition for selections. The test at $s\in S\setminus P$ concerns $|N(s)\cap P|+|N(s)\cap U|$, where capping at 2 does not matter. At the other vertices only $P$ matters. A smaller fort has the form $P'\cup V$, and whether it is a fort different from $P\cup U$ is decided by $P'$ and the record of $(P'\cap S,V)$. So the type of $(P\cap S,U)$ decides whether $P\cup U$ is a minimal fort. Let $y_t(R)$ be the number of sets $P$ that complete the type $t$.\end{proof}

Suppose that $x(D)\le x(C)$ and $y(R')\le y(R)$ componentwise. Then
\begin{equation}\label{eq:exchange} \dd(C\cup R)-\dd(D\cup R)\ \ge\ \dd(C\cup R')-\dd(D\cup R'),\end{equation}
because the difference of the two sides is $c\sum_t(x_t(C)-x_t(D))(y_t(R)-y_t(R'))$. We use Dickson's lemma: every subset of $\mathbb N^r$ has finitely many minimal elements, and every element lies above one of them. Equivalently, every infinite sequence in $\mathbb N^r$ has two members $a_i\le a_j$ with $i<j$.

\begin{theorem}[Replacement]\label{th:repl} For all $c$ and $k$ there is a number $f$ with the following property. Let $C$ be a part with $k$ boundary vertices such that $n\le c\,m$ holds for $C\cup R'$ whenever $|R'|\le f$. Then there is one part $D$ with $|D|\le f$ such that $m(D\cup R)\le m(C\cup R)$ and $\dd(D\cup R)\le\dd(C\cup R)$ for all rests $R$.\end{theorem}
\begin{proof} Choose a finite list $\mathcal B$ of rests such that every $y(R)$ lies above $y(R')$ for some $R'\in\mathcal B$. For the parts $C$ with $\dd(C\cup R')\ge0$ for all $R'\in\mathcal B$ consider the vectors $\bigl(x(C),(\dd(C\cup R'))_{R'\in\mathcal B}\bigr)$, which have entries in $\mathbb N$. Choose a finite list $\mathcal A$ of such parts so that every vector lies above that of some $D\in\mathcal A$. Let $f$ bound all sizes in $\mathcal A$ and $\mathcal B$. For $C$ as in the theorem take $D\in\mathcal A$ below it. Lemma~\ref{lem:glue} gives the first claim, and \eqref{eq:exchange} with $R'\in\mathcal B$ below $R$ gives the second.\end{proof}
The proof gives no bound for $f$. In particular, the theorem says nothing about the size or the connectivity of a smallest counterexample.

\subsection*{Bounded treewidth}
Let $k=w+1$. Let $\mathcal P$ be the smallest class of parts that contains the empty part and is closed under
\begin{itemize}
\item \emph{union}: $C_1\cup C_2$ for disjoint $C_1,C_2$ over the same $S$,
\item \emph{exchange} $\Phi_{i,A}$ for $i\in S$ and $A\subseteq S\setminus\{i\}$: the vertex with label $i$ becomes a vertex of the part and is joined to $A$, and a new vertex, not adjacent to the part, receives the label $i$.
\end{itemize}
A graph with at least $k$ vertices has treewidth at most $w$ if and only if it is $C\cup R_0$ with $C\in\mathcal P$ and a graph $R_0$ on $S$. This follows from tree decompositions in which all bags have $k$ vertices and neighboring bags share $k-1$. Let $\mathcal R$ be the class of rests obtained from the graphs on $S$ by $R\mapsto R\cup C'$ with $C'\in\mathcal P$, and by $R\mapsto R^{i,A}$, where $C\cup R^{i,A}=\Phi_{i,A}(C)\cup R$. The types after an operation are determined by the types before. So all operations act on the vectors $x$ and $y$ by linear or bilinear maps with coefficients in $\mathbb N$, and they are monotone.

Consider the following algorithm.
\begin{enumerate}[label=(\arabic*)]
\item Start with the empty part and apply the operations to the parts in the list. Add a result $C$ unless $x(D)\le x(C)$ for some $D$ in the list. When nothing can be added, call the list $\mathcal A_0$.
\item Start with all graphs on $S$. Apply $R\mapsto R^{i,A}$, and $R\mapsto R\cup C'$ for $C'\in\mathcal A_0$. Add a result unless its vector $y$ lies above one in the list. When nothing can be added, call the list $\mathcal B$.
\item Start with the empty part and apply the operations to the parts in the list. If $\dd(C\cup R')<0$ for the empty part or a result $C$ and some $R'\in\mathcal B$, stop with this counterexample. Otherwise add $C$ unless some $D$ in the list satisfies $x(D)\le x(C)$ and $\dd(D\cup R')\le\dd(C\cup R')$ for all $R'\in\mathcal B$.
\end{enumerate}
\begin{theorem}\label{th:decide} For all $w$ and $c$ this algorithm terminates. If it stops with a counterexample, this graph has treewidth at most $w$ and $n>c\,m$. Otherwise $n\le c\,m$ holds for all graphs of treewidth at most $w$ with at least $w+1$ vertices.\end{theorem}
\begin{proof} In each step no added vector lies above an earlier one, and all entries are in $\mathbb N$. So all lists are finite by Dickson's lemma. By monotonicity and induction over the construction, every $x(C)$ with $C\in\mathcal P$ lies above one from $\mathcal A_0$, and every $y(R)$ with $R\in\mathcal R$ lies above one from $\mathcal B$.

Suppose that step (3) ends without a counterexample, with the list $\mathcal A$. Write $D\preceq C$ if $x(D)\le x(C)$ and $\dd(D\cup R)\le\dd(C\cup R)$ for all $R\in\mathcal R$. By \eqref{eq:exchange} it suffices to have the second condition for all $R\in\mathcal B$. We show that every $C\in\mathcal P$ has some $D\in\mathcal A$ with $D\preceq C$. Let $C=C_1\cup C_2$ and $D_i\preceq C_i$ with $D_i\in\mathcal A$. Since $R\cup C_2$ and $R\cup D_1$ belong to $\mathcal R$ for all $R\in\mathcal R$,
\[ \dd(C_1\cup C_2\cup R)\ge\dd(D_1\cup C_2\cup R)\ge\dd(D_1\cup D_2\cup R). \]
So $D_1\cup D_2\preceq C$, and by the end condition some $D\in\mathcal A$ satisfies $D\preceq D_1\cup D_2$. Let $C=\Phi_{i,A}(C_1)$ and $D_1\preceq C_1$. As $R^{i,A}\in\mathcal R$, we get $\Phi_{i,A}(D_1)\preceq C$ and conclude as before. Finally, every graph $R_0$ on $S$ belongs to $\mathcal B$, so $\dd(C\cup R_0)\ge\dd(D\cup R_0)\ge0$.\end{proof}
The finitely many graphs with at most $w$ vertices can be checked directly. So for every fixed $w$ it is decidable whether $n\le3m$ holds for all graphs of treewidth at most $w$, and if this is true, there is a finite certificate. We ran the algorithm for forests and for pathwidth at most two (using only exchanges), where it confirms $n\le3m$. These cases are contained in Theorem~\ref{th:tw}. For width three the number of types was too large for our program.

Several ingredients have precedents. Replacing a part with a small boundary by one of bounded size is standard for problems of finite integer index~\cite{meta}. There the parts fall into finitely many classes up to a constant, whereas here the vectors $x(C)$ are unbounded and are only compared. Width-based automated theorem proving~\cite{widthatp} decides graph statements on graphs of bounded width, for properties whose dynamic programs have a number of states bounded in terms of the width. Rosenfeld~\cite{rosenfeld}, extending work of Rote on minimal dominating sets, expresses the largest number of definable vertex sets in trees by bilinear systems, and approximates its growth rate from above. He notes that the method extends to bounded treewidth. Theorem~\ref{th:decide} concerns the smallest number instead, and a linear bound in place of an exponential growth rate.

\subsection*{Local changes}
\begin{theorem}\label{th:local} For every $k$ there is a number $N(k)$ such that the following holds in every graph. If a set $C$ has at most $k$ outside neighbors and $|C|>N(k)$, then there are two distinct minimal forts that agree outside $C$.\end{theorem}
\begin{proof} We may assume that $C$ has exactly $k$ outside neighbors, and take the maximum over the smaller numbers at the end. Let $G=C\cup R$ and $Y=\{t:y_t(R)\ge1\}$, and suppose that there is no such pair. Then $x_t(C)\le1$ for all $t\in Y$, because two selections of type $t$ can be completed by the same set $P$. For every set $Y$ that occurs for some rest, fix one rest $R_Y$ with this set. Then $m(C\cup R_Y)\le\sum_{t}y_t(R_Y)=:\mu_Y$. By Theorem~\ref{th:rank}, $|C|\le6\mu_Y^2$. Let $N(k)$ be the maximum of these finitely many numbers.\end{proof}
\begin{lemma}\label{lem:forest} Let $C_1,\dots,C_s$ be disjoint vertex sets such that for each $i$ there are $r_i\ge1$ minimal forts that agree outside $C_i$. If $s\ge1$, then $m\ge1+\sum_i(r_i-1)$.\end{lemma}
\begin{proof} For each $i$ join these $r_i$ forts by a path $Q_i$, and consider the graph on the set of minimal forts formed by all these paths. The ends of an edge of $Q_i$ differ, but only inside $C_i$, so different paths have no common edge. Suppose that there is a cycle, and let it use an edge of $Q_i$. Along the cycle, the intersection of the current fort with $C_i$ changes only at edges of $Q_i$. The vertices of $Q_i$ have different intersections with $C_i$. So these intersections perform a closed walk on a path, which uses every edge an even number of times. But the cycle uses each edge at most once, a contradiction. So the graph is a forest with $\sum_i(r_i-1)$ edges.\end{proof}
\begin{corollary}\label{cor:cw} For every $w$ there is $c_w>0$ with $m\ge c_wn$ for all graphs of treewidth at most $w$.\end{corollary}
\begin{proof} Take a rooted tree decomposition of width at most $w$ in which every node has at most two children, and assign each vertex to the highest bag containing it. Let $k=4(w+1)$ and $M=N(k)+1$. Cutting edges greedily from the leaves, we divide the tree into subtrees to which at least $M$ and at most $2M+w+1$ vertices are assigned, with at most one exception. Let there be $q$ subtrees. They are connected by $q-1$ cut edges, so at least $3q/5$ of them meet at most four cut edges. The vertices assigned to such a subtree have at most $4(w+1)$ outside neighbors, since these lie in the bags at the ends of the cut edges. Except for one subtree, Theorem~\ref{th:local} applies with $r_i=2$, and Lemma~\ref{lem:forest} gives $m\ge3q/5$. As $q\ge n/(2M+w+1)$, the claim follows.\end{proof}

\section{Vertices whose deletion does not help}\label{sec:obst}
Proposition~\ref{small} suggests an approach to the conjecture. If every core had a vertex $v$ that lies in more minimal forts than it has spoilers, or at least a vertex whose deletion lowers $m$, the conjecture would follow. Both statements are false. The next two examples distinguish these deletion criteria from the original conjecture.
\begin{proposition}\label{astra} Let $G$ have the vertices $0,\dots,9$ and the edges $01$, $03$, $07$, $09$, $12$, $14$, $18$, $25$, $26$, $27$, $35$, $38$, $45$, $46$, $47$, $78$, $89$. Then $G$ is 2-connected, $m=8$, every vertex has at least as many spoilers as there are minimal forts through it, and $m(G-v)\ge8$ for every vertex $v$.\end{proposition}
The proof is a finite check, which is part of the formal verification. This graph satisfies $n\le3m$ comfortably, so it does not contradict the conjecture. It shows that the conditions of Proposition~\ref{small} on single vertices cannot be contradicted without using $n>3m$. Deleting the vertices 1 and 7 leaves only three minimal forts.

The inequality between spoilers and forts can even be strict at every vertex, so no weighting of the vertices rescues the approach. This happens for the 2-connected graph with the vertices $0,\dots,11$ and the 19 edges $\{0,5\}$, $\{0,6\}$, $\{0,9\}$, $\{1,2\}$, $\{1,4\}$, $\{1,6\}$, $\{1,10\}$, $\{2,3\}$, $\{2,6\}$, $\{2,7\}$, $\{2,9\}$, $\{3,8\}$, $\{3,11\}$, $\{4,6\}$, $\{5,9\}$, $\{6,7\}$, $\{6,10\}$, $\{6,11\}$, $\{8,11\}$, which has $m=11$.

By Proposition~\ref{small}, it would suffice that every core has a set of at most three vertices whose deletion lowers $m$. We do not know a core without such a set, but we have no proof.

\section{Random stalled sets}

A proper set of blue vertices is stalled if no force is possible. Its complement contains a minimal fort. Thus for \emph{any} random proper stalled set $B$,
\begin{equation}\label{eq:basic}
 1\le\sum_{F\in\M}\Prob(B\cap F=\varnothing).
\end{equation}
We also use this observation inside a fort. If $H$ is a fort write $H^\circ=\{v:N[v]\subseteq H\}$ and $\M_H=\{F\in\M:F\subseteq H\}$. In particular $H=V(G)$ is allowed when $n>0$.

Mark the vertices of $H$ independently with probability $p\in(0,1)$. Take as blue all vertices outside $H$ and precisely those marked vertices of $H^\circ$ with at least two unmarked neighbors. Every blue vertex inside $H$ has at least two white neighbors. No vertex outside $H$ has a neighbor in $H^\circ$, so its test is unchanged. The blue set is proper since a blue vertex inside $H$ requires white neighbors. The missed minimal fort therefore lies in $\M_H$.

\begin{theorem}\label{th:product}
For each $F\in\M_H$, choose $A_F\subseteq F\cap H^\circ$ and a set $C_v\subseteq N(v)$ of $r_v\ge2$ neighbors for every $v\in A_F$. Suppose each vertex belongs to at most $k$ of these sets for this $F$, where $k\ge1$ can depend on $F$. Put
\[
 s_r=1-p^r-r(1-p)p^{r-1},\qquad Q_{r,k}=1-s_r(1-(1-p)^k).
\]
Then
\[
 \Prob(B\cap F=\varnothing)\le\prod_{v\in A_F}Q_{r_v,k}^{1/k}.
\]
In particular the sum of these products over $\M_H$ is at least one.
\end{theorem}
\begin{proof}
Let $X_v$ be the mark bit and $Y_v$ the indicator that at least two members of $C_v$ are unmarked. A miss implies $\prod_{v\in A_F}(1-X_vY_v)=1$.

Replace the leading occurrence of each $X_v$ by an independent copy, one vertex at a time, keeping the original bit for all neighbor tests. Each replacement weakly increases the expectation. Conditional on all other bits, the factor for $v$ decreases weakly in $X_v$, since $v\notin C_v$. The product of the other factors increases weakly, since marking a neighbor can only spoil their tests. For two such functions $a,b$ of the bit, the covariance is $p(1-p)(a(1)-a(0))(b(1)-b(0))\le0$. The replacement makes this covariance zero without changing the means. Integrating out the new bits gives the upper bound $\E\prod_v(1-pY_v)$.

We use the equal-exponent case of Finner's inequality~\cite{finner}. For nonnegative functions $g_v$ of independent coordinates, if each coordinate occurs in at most $k$ functions, then
\[
 \E\prod_v g_v\le \prod_v(\E g_v^k)^{1/k}.
\]
Indeed, integrate one coordinate at a time, applying ordinary H\"older with $k$ equal exponents to those functions using the coordinate and padding with constant ones. Each affected function becomes its conditional $k$-norm. No new coordinates enter the functions, and successive norms give the full $k$-norm. Now $\Prob(Y_v=1)=s_{r_v}$, so $g_v=1-pY_v$ has $k$th moment $Q_{r_v,k}$. This proves the claimed bound.
\end{proof}

Take $p=1/3$ and $H=V(G)$. Write $a(F)$ for the maximum number of distinct vertices of $F$ to which pairs of neighbors can be assigned with the pairs mutually disjoint. A vertex serving as a center may belong to another center's pair. Since $Q_{2,1}=23/27$,
\begin{equation}\label{eq:pairs}
 m\ge (27/23)^{\min_{F\in\M}a(F)}.
\end{equation}
If the minimum and maximum degrees are $\delta\ge2$ and $\Delta$, use all vertices of $F$ and their full neighborhoods. Each bit occurs as a neighbor at most $\Delta$ times. Since $s_r$ is nondecreasing in $r$, writing $f=\min_{F\in\M}|F|$ gives
\begin{equation}\label{eq:degree}
 m\ge Q_{\delta,\Delta}^{-f/\Delta}.
\end{equation}
In cubic graphs $Q_{3,3}=349/729$. For any disjoint nonempty forts $H_j$ in such a graph we obtain
\begin{equation}\label{eq:regions}
 m\ge\sum_j (729/349)^{\min_{F\in\M_{H_j}} |F\cap H_j^\circ|/3}.
\end{equation}
The subfamilies counted in this sum are disjoint.

\section{Girth and symmetry}\label{sec:girth}

Assume $\delta\ge3$ and let $g$ be the length of a shortest cycle. Define
\[
 L(h)=1+\delta\sum_{j=0}^{h-1}(\delta-1)^j,\quad
 h_0=\lfloor(g-1)/4\rfloor,\quad h_1=\lfloor(g-3)/4\rfloor .
\]

\begin{proposition}\label{prop:girth}
Every fort $F$ has $|F|\ge L(h_0)$ and $a(F)\ge L(h_1)$. Consequently
\[
 m\ge\max\{Q_{\delta,\Delta}^{-L(h_0)/\Delta},(27/23)^{L(h_1)}\}.
\]
\end{proposition}
\begin{proof}
Start at one vertex of $F$. Choose $\delta$ different neighbors at the root and $\delta-1$ forward neighbors, excluding the predecessor, at each subsequent center. A chosen neighbor in $F$ becomes a center of the next generation. A chosen neighbor outside $F$ sees the present center and therefore has another neighbor in $F$, which we take as the next center along that branch.

These paths do not backtrack. Up to radius $R$ with $2R<g$ they are simple and different paths from the root have distinct endpoints. A repetition gives a short cycle, and two different simple paths to one vertex contain a cycle of length at most $2R$. After $h_0$ generations the radius used is at most $2h_0$. This gives the size bound. For $h_1$ generations, also choose the forward neighbors of the last centers. The radius is at most $2h_1+1$, so all the immediate neighbor sets chosen at the centers are pairwise disjoint. Retaining two at each center proves the second claim. Apply \eqref{eq:pairs} and \eqref{eq:degree}.
\end{proof}

For instance a cubic graph of girth at least 21 has $f\ge94$, hence $m\ge\lceil(729/349)^{94/3}\rceil=10\,558\,425\,890$. This threshold alone gives no bound linear in $n$ at fixed girth. We next obtain one with a symmetry assumption.

\begin{theorem}\label{th:orbit}
In a nonempty $d$-regular graph with $d\ge3$, let $a$ be the smallest vertex orbit size under automorphisms, and set $c=1+d/2$. If every minimal fort has size at least an integer $L\ge10$, then
\[
 m>a\frac{(5/4)^L-3}{3c^2L^2}.
\]
In particular, at girth at least 17, $m>2a/3$. Thus $3m\ge n$ whenever $a\ge n/2$, including all vertex-transitive graphs in this range.
\end{theorem}
\begin{proof}
Use the sampling rule on the full vertex set with $p=1/3$. The miss event $E_F$ uses only coordinates in $U_F=N[F]$. Each vertex of $U_F-F$ receives at least two edges from $F$, so $|U_F|\le c|F|$. Theorem~\ref{th:product} gives $\Prob(E_F)\le(4/5)^{|F|}$. In fact $349/729<(4/5)^3$, and for $d\ge4$ we have
\[
 Q_{d,d}\le (1+2d)/3^d+(2/3)^d.
\]
At four this is $25/81<(4/5)^4$, and each term decreases by a factor at most $2/3$ at every increment.

Join distinct events when their $U$ sets intersect. Each event is independent of the joint family of its nonneighbors other than itself. Put
\[
 x_F=((4/5)\exp(1/L))^{|F|},\quad
 w_F=-\log(1-x_F),\quad A_v=\sum_{F:v\in U_F}w_F.
\]
All logarithms are natural. We claim that $A_v>1/(cL)$ somewhere. Otherwise the total weight of the neighbors of $F$ is at most $\sum_{v\in U_F} A_v\le |F|/L$, giving
\[
 \Prob(E_F)\le x_F\prod_{J\sim F}(1-x_J).
\]
The asymmetric Lov\'asz local lemma would give positive probability of missing no fort, which is impossible. To recall the argument~\cite{ell,spencer}, each event conditioned on avoiding any subset of the others has probability at most its own $x_F$. Induct on the size of the conditioning set. Its avoidance has positive probability by the chain rule for smaller sets. Condition first on avoiding nonneighbors, which leaves the probability unchanged. If neighbors remain, further conditioning increases the upper bound by at most the reciprocal of their conditional joint avoidance probability. This denominator is at least the product of their $1-x_J$ by the chain rule and the induction hypothesis. This proves the induction, and a final chain rule gives the contradiction.

The quantity $A_v$ is constant on each orbit. Summing yields
\[
 \frac{a}{cL}<\sum_v A_v=\sum_F |U_F|w_F\le c\sum_F|F|w_F.
\]
For $s\ge L$ put $z_s=((4/5)\exp(1/L))^s$. The sequence $s z_s$ decreases since the successive ratio is at most $(1+1/L)(4/5)L/(L-1)<1$. Thus
\[
 s[-\log(1-z_s)]\le\frac{s z_s}{1-z_s}\le
 \frac{L z_L}{1-z_L}<\frac{3L}{(5/4)^L-3}.
\]
Substitution proves the first assertion.

At girth at least 17 take $L=1+d\sum_{j=0}^3(d-1)^j$ by Proposition~\ref{prop:girth}. Since $L\ge1+15d$, we have $L\ge46$ and $c\le (5/2)L/46$. The coefficient of $a$ is therefore at least
\[
 \frac{46^2((5/4)^L-3)}{3(5/2)^2 L^4}.
\]
This increases for integers $L\ge46$ since $5/4>(47/46)^4$, and exceeds $0.72$ at 46.
\end{proof}

For an application without symmetry, take at least two disjoint connected cubic graphs of girth at least 17, each with at most $90\,313$ vertices. Such pieces exist. For example, Exoo constructed a cubic graph of girth 18 on 2560 vertices~\cite[Figure~13 and accompanying text]{cages}. Remove an edge $a_j b_j$ from each and connect $b_j$ to $a_{j+1}$ cyclically. Any new cycle crosses all pieces and uses a path of length at least 16 inside each. The vertices of piece $j$ other than $a_j,b_j$ form a fort $H_j$, since each omitted endpoint has two neighbors in it. At most four members of $H_j$ lie outside $H_j^\circ$. By \eqref{eq:regions} each piece contributes at least $(729/349)^{(46-4)/3}$ minimal forts. Three times this quantity exceeds $90\,313$, so $3m\ge n$ for any number of pieces.

\section{Choosing a vertex from every minimal fort}\label{sec:trans}
Theorem~\ref{th:orbit} needs a large girth. We now obtain bounds for symmetric graphs without this assumption. Instead of a random blue set that avoids forts, we choose one vertex from every minimal fort. The proof of Lemma~\ref{lem:choice} is a counting argument of the type introduced by Rosenfeld for nonrepetitive colorings and stated in general form by Wanless and Wood~\cite{ww}. Their theorem on independent transversals uses the same optimization. We need a version with weights, because minimal forts have very different sizes and only the loads are controlled.

Let $G$ have minimum degree $\delta\ge3$ and maximum degree $\Delta$, and write $d(v)$ for the degree of $v$. Let $\mathcal G$ be a finite family of nonempty vertex sets, and let $\mu_F$ be a probability distribution on $F$ for each $F\in\mathcal G$. The \emph{load} of $v$ is $\sum_{F\ni v}\mu_F(v)$. A \emph{choice} $f$ assigns to every $F\in\mathcal G$ a vertex $f(F)\in F$. It is \emph{good} if every vertex $u$ of $S=f(\mathcal G)$ has at least two neighbors outside $S$. Then its restriction to a subfamily is good. Let $\omega(\mathcal G)$ be the sum of $\prod_F\mu_F(f(F))$ over all good choices $f$, with $\omega(\varnothing)=1$. Put
\[ \beta=1-\frac1\delta,\qquad x=(\delta^2\Delta)^{-1/(\delta-1)},\qquad \kappa(\delta,\Delta)=\beta x. \]
\begin{lemma}\label{lem:choice} If all loads are at most $\kappa(\delta,\Delta)$, then $\omega(\mathcal G)\ge\beta\,\omega(\mathcal G\setminus\{F\})$ for every $F\in\mathcal G$. In particular, a good choice exists.\end{lemma}
\begin{proof} We use induction on $|\mathcal G|$. Let $\mathcal G'=\mathcal G\setminus\{F\}$. By induction, $\omega(\mathcal G'\setminus\{F_1,\dots,F_j\})\le\beta^{-j}\omega(\mathcal G')$ for distinct $F_1,\dots,F_j\in\mathcal G'$. Extend all good choices on $\mathcal G'$ by all choices for $F$. The total weight is $\omega(\mathcal G')$. Suppose that such an extension with $f(F)=v$ is not good. Then some $u\in S$ has at least $d(u)-1$ neighbors in $S$, and this fails without $F$.

If $u=v$, there is a set $A$ of $d(v)-1$ neighbors of $v$ that are all chosen by members of $\mathcal G'$. There are $d(v)$ possible sets $A$. Different vertices are chosen by different members. For fixed members $F_a$ $(a\in A)$ the weight of the good choices on $\mathcal G'$ with $f(F_a)=a$ for all $a\in A$ is at most $\beta^{-|A|}\omega(\mathcal G')\prod_a\mu_{F_a}(a)$. Summing over the $F_a$ gives at most $(\kappa/\beta)^{d(v)-1}\omega(\mathcal G')=x^{d(v)-1}\omega(\mathcal G')$ for each $A$.

If $u\ne v$, then $u$ is a neighbor of $v$, and $u$ and $d(u)-2$ further neighbors of $u$ are chosen by members of $\mathcal G'$. For fixed $u$ there are $d(u)-1$ possible sets of further neighbors, and each contributes at most $x^{d(u)-1}\omega(\mathcal G')$.

The functions $(d-1)x^{d-1}$ and $dx^{d-1}$ are nonincreasing for $d\ge\delta$, because $x\le1-1/\delta$. Indeed $x^{\delta-1}\le\delta^{-3}<\e^{-1}<(1-1/\delta)^{\delta-1}$. So for each $v$ the weight of the bad extensions is at most $\mu_F(v)\,\omega(\mathcal G')$ times
\[ \delta x^{\delta-1}+\Delta(\delta-1)x^{\delta-1}\le\delta\Delta x^{\delta-1}=1-\beta. \]
Summing over $v\in F$ proves the claim.\end{proof}
\begin{lemma}\label{lem:nochoice} In a graph with minimum degree at least two and $m<n$, the family $\M$ of all minimal forts has no good choice.\end{lemma}
\begin{proof} Let $f$ be good and $S=f(\M)$. Then $|S|\le m<n$, so $V(G)\setminus S$ is nonempty. It is a fort, since every vertex outside it has at least two neighbors in it. It contains a minimal fort $F$, but $f(F)\in F\cap S$, a contradiction.\end{proof}
\begin{theorem}\label{th:dense} Let $G$ have minimum degree $\delta\ge3$ and maximum degree $\Delta$. Then some nonempty $X\subseteq V(G)$ contains more than $\kappa(\delta,\Delta)|X|$ minimal forts.\end{theorem}
\begin{proof} If $m\ge n$, take $X=V(G)$, since $\kappa<1$. Otherwise Lemmas~\ref{lem:choice} and~\ref{lem:nochoice} show that for all distributions $\mu_F$ on the minimal forts some load exceeds $\kappa$. By compactness of the product of the probability simplices and continuity of the maximum load, the least possible value $\rho$ of the maximum load is greater than $\kappa$. By linear programming duality, $\rho$ is the maximum of $|\{F\in\M:F\subseteq X\}|/|X|$ over all nonempty $X$.\end{proof}
\begin{theorem}\label{th:orbit2} Let $G$ be $d$-regular with $d\ge3$, and let every orbit of the automorphism group have at least $a$ vertices. Then $m\ge n$ or $m>\kappa_da$, where
\[ \kappa_d=\Bigl(1-\frac1d\Bigr)d^{-3/(d-1)}. \]
\end{theorem}
\begin{proof} Let $m<n$ and take the uniform distributions. The load $\sum_{F\ni v}1/|F|$ is constant on orbits, and it exceeds $\kappa_d$ on some orbit $O$. The sum of all loads is $m$. So $m>\kappa_d|O|\ge\kappa_da$.\end{proof}
\begin{corollary}\label{cor:vt} Let $G$ be a nonempty vertex-transitive graph of degree $d$. If $d\ge8$, then $n<3m$.\end{corollary}
\begin{proof} The numbers $\kappa_d$ increase with $d$, and $\kappa_8=\frac78\cdot8^{-3/7}>0.358$.\end{proof}
So the conjecture holds for all Cayley graphs with at least eight generators, counted with inverses. For smaller degrees we obtain a linear bound with a larger constant from a theorem of Haxell on independent transversals.
\begin{theorem}\label{th:haxell} Let $G$ have minimum degree at least two and maximum degree $\Delta$. Then $m\ge n$, or some nonempty $X\subseteq V(G)$ contains more than $|X|/(2\Delta)$ minimal forts. In particular, $n<6m$ for all nonempty vertex-transitive graphs of degree at least three.\end{theorem}
\begin{proof} Suppose that $m<n$ and that every $X$ contains at most $|X|/(2\Delta)$ minimal forts. We use Haxell's theorem in the form of Graf and Haxell~\cite[Theorem~2]{graf}, following~\cite{haxell}. Let the vertex set of a graph be partitioned into $V_1,\dots,V_r$ such that for every nonempty $I$ the graph induced by $\bigcup_{i\in I}V_i$, after deleting edges within each part, has no total dominating set of size at most $2(|I|-1)$. Then there is an independent set with one vertex from each $V_i$. Apply this to the graph whose vertices are the pairs $(v,F)$ with $v\in F\in\M$, where $(v,F)$ and $(u,J)$ are adjacent if $F\ne J$ and $uv$ is an edge of $G$. The parts are indexed by the forts. Pairs with the same first coordinate are nonadjacent. If $X$ is the union of $j\ge1$ minimal forts, then $|X|\ge2\Delta j$. The first entries of the neighbors of at most $2(j-1)$ pairs lie in the union of at most $2(j-1)$ open neighborhoods, of size at most $2\Delta(j-1)<|X|$. So there is a choice $f$ for which $f(\M)$ is independent in $G$. Every chosen vertex has all its neighbors, hence at least two, outside $f(\M)$. This contradicts Lemma~\ref{lem:nochoice}.

If $G$ is vertex-transitive, the uniform distributions give every vertex the load $m/n$. So every $X$ contains at most $(m/n)|X|$ minimal forts. For $d=3$ we get $m>n/6$. For $d\ge4$ Theorem~\ref{th:orbit2} gives $m>\kappa_4 n=3n/16>n/6$ in the case $m<n$, since both factors of $\kappa_d$ increase with $d$ (the function $\log d/(d-1)$ decreases).\end{proof}
For general graphs these results give only one set $X$ with many minimal forts, and it may be small.

\emph{Remark.} A fort $F$ is a private fort of $v\in S$ if $F\cap S=\{v\}$. Curtis, Hogben and Roux~\cite{curtis} study the largest size $\mathrm{ZIR}(G)$ of a set in which every vertex has a private fort. They prove $\mathrm{ZIR}(G)\ge n/2$ for minimum degree at least three. This does not give a lower bound for $m$, because private forts need not be minimal, and the minimal forts inside them may avoid $S$. For example, let $G$ be a 4-cycle with two leaves attached to one of its vertices. The only minimal forts are the pair of leaves and the pair of neighbors of this vertex on the cycle. So $m=2$. But the two leaves and the opposite vertex of the cycle have private forts, so $\mathrm{ZIR}(G)\ge3$.

\subsection*{Degree seven}
The preceding weighted count ignores a restriction on a bad extension. The six old vertices witnessing failure must have been chosen by \emph{distinct} forts. We first show that, in degree seven, the weights of the assignments excluded by this restriction are large enough to matter.

\begin{theorem}\label{th:seven}
Every nonempty vertex-transitive graph of degree seven satisfies $n<3m$.
\end{theorem}
\begin{proof}
Suppose $\rho=m/n\le1/3$. For $v\in V(G)$ put
\[
 c=\sum_{F\in\M:\ v\in F}|F|^{-2}.
\]
Transitivity makes both $c$ and the load $\sum_{F\ni v}|F|^{-1}=\rho$ independent of $v$.

\smallskip\noindent\emph{Step 1. We have $c>1/30$.}
Choose vertices independently with probability $1/4$. For each $F$ forbid the event that no vertex of $F$ is chosen. Also forbid the event that every vertex of
\[
 B(u,w)=N[u]\setminus\{w\},\qquad w\in N(u),
\]
is chosen, for every ordered pair $(u,w)$ of adjacent vertices. Avoiding all events would give a set meeting all minimal forts with at least two unchosen neighbors at every chosen vertex, contrary to Lemma~\ref{lem:nochoice}.

Use the lopsided local lemma~\cite{lopsided}, joining only events of opposite kinds whose vertex sets intersect. For an event $E$, force its bits to the required values in an independent sample. The result has the conditional law given $E$. Each nonneighbor that occurred still occurs, since opposite kinds use disjoint bits and overlapping events of the same kind require the same values. Thus for joint avoidance $D$ of any set of nonneighbors, $\Pr(D\mid E)\le\Pr(D)$, so $\Pr(E\mid D)\le\Pr(E)$ whenever $\Pr(D)>0$. This is precisely the bound needed in the conditional-probability proof of Theorem~\ref{th:orbit}.

Assign parameters $b^{|F|}$ and $q^7$ respectively, where $b=79/100$ and $q=3/8$. Every vertex belongs to 49 indexed sets $B(u,w)$, seven with that vertex as center and six for each adjacent center. Since $b(1-q^7)^{49}>3/4$, the local lemma inequality holds for the first kind. For every integer $s\ge1$,
\[
 s^2[-\log(1-b^s)]\le \frac{s^2 b^s}{1-b^s}<12.
\]
For $1\le s\le8$ this follows by substituting in $(s^2+12)79^s<12\cdot100^s$. Thereafter $s^2b^s$ decreases since $b(9/8)^2<1$, and the denominator increases. If $c\le1/30$, the product of the avoidance factors for the neighbors of any second-kind event is at least $\exp(-7\cdot 12c)$. Hence
\[
 q^7\exp(-7\cdot12c)\ge(q\exp(-2/5))^7>(1/4)^7,
\]
where $\log(3/2)>2/5$ follows by integrating $1/t$ on $[1,3/2]$ and using strict convexity. Both local lemma inequalities would hold, a contradiction.

\smallskip\noindent\emph{Step 2. Bound the weight of distinct assignments.}
For each vertex $i$ independently draw a random fort $J_i$ from \emph{all} the minimal forts through $i$, with probability $1/(\rho |J_i|)$ for a given such fort. For a six-element set $A$, let $P(A)$ be the probability that the six draws are distinct. We claim that for every $v$,
\[
 \frac1{49}\sum_{(u,w):\,v\in B(u,w)}
 P(B(u,w)\setminus\{v\})\ \le\ 1-\frac{25c}{42\rho^2}.
\]
The left side is constant by transitivity, so average also over $v$. Equivalently, choose $u$ uniformly, omit a uniform neighbor $w$, then delete a uniform $v\in B(u,w)$ to form $A$. For each $i\in N(u)$ and each $J\ni i$ choose a partner $j\ne i$ in $N[u]\cap J$. This is possible since either $u\in J$ or the fort test at $u$ gives a second neighbor. For this fixed pair $i,j$, the chance both remain in $A$ is at least $(5/7)(5/7)$. The first omission has at most two forbidden neighbors and the second deletion must avoid two of seven vertices.

For fixed $u$, count the indices $i\in N(u)\cap A$ for which $J_i$ equals the draw of its retained partner for $J_i$. By independence the expected count is at least
\[
 \frac{25}{49}\sum_{i\in N(u)}\sum_{J\ni i}\frac{1}{\rho^2|J|^2}
 =\frac{25c}{7\rho^2},
\]
where the inner sum has the same value at each neighbor. The count is zero for distinct draws and at most six otherwise. This proves the claim without any independence assumption between the counted coincidences.

\smallskip\noindent\emph{Step 3. Repeat the extension argument.}
For every subfamily of $\M$ use the uniform distributions on its forts. We prove the conclusion of Lemma~\ref{lem:choice} with $\beta=6/7$ by the same induction, replacing the load hypothesis by the preceding estimates. For a fixed value $v$ of the new choice, failure requires that all six vertices of $A=B(u,w)\setminus\{v\}$ have already been chosen for some indexed set $B(u,w)$ containing $v$. For an injective assignment of old forts to these vertices the inductive deletion bound is $\beta^{-6}\omega(\mathcal G')$ times the product of the six reciprocal fort sizes. Enlarging the sum to all injective assignments from $\M$ gives exactly $\rho^6 P(A)$ for the sum of those products. Thus for fixed $v$ the fraction of old good weight lost is at most the first term of
\[
 49(\rho/\beta)^6\left(1-\frac{25c}{42\rho^2}\right)
 \le 49(7/18)^6\left(1-\frac{25}{42}\frac9{30}\right)
 < \frac17=1-\beta .
\]
To justify the first inequality, note that this term equals $49\beta^{-6}\rho^4\bigl(\rho^2-\frac{25c}{42}\bigr)$. Since $c>1/30$, it is less than $49\beta^{-6}\rho^4\bigl(\rho^2-\frac{25}{1260}\bigr)$. If this is positive, then both factors that depend on $\rho$ are positive and increasing, so its value is largest at $\rho=1/3$. Otherwise there is nothing to show.
Averaging over the new choice proves the induction, beginning with the empty family. It gives a good choice on $\M$, contradicting Lemma~\ref{lem:nochoice}.
\end{proof}
Together with Corollary~\ref{cor:vt}, this proves the strict bound for degrees at least seven. The argument does not give the same conclusion for degrees three through six.

\section{Prescribed degree sequences}

\begin{theorem}\label{th:random}
Fix an integer $D\ge3$. At each order $n$ take any realizable labeled degree sequence with all entries between $3$ and $D$. For $G$ chosen uniformly from its simple realizations there exists $\gamma_D>1$ such that
\[
 \Prob(m(G)\ge\gamma_D^n)\longrightarrow 1
\]
as $n$ grows, uniformly over these sequences.
\end{theorem}
\begin{proof}
For any fort $F$ let $U=N[F]$, $s=|F|$ and $b=|U-F|$. The boundary receives at least $2b$ edges from $F$, and vertices of $F$ have degree sum at least $3s$. Thus the number of edges spanned by $U$ satisfies
\begin{equation}\label{eq:density}
 e(U)\ge\max\{2b,3s/2+b\}\ge (6/5)(s+b).
\end{equation}
Use the first term for $b\ge3s/2$ and the second otherwise. Also $|U|\le (1+D/2)s$. If no set of size from $1$ to $\eps n$ spans at least $6/5$ times its size in edges, then $f>\eps n/(1+D/2)$. Theorem~\ref{th:product} at $p=1/3$ with full neighborhoods and $k=D$ gives the result on that event with
\[
 \gamma_D=\left(1-\frac{20}{27}(1-(2/3)^D)\right)^{-\eps/[D(1+D/2)]}.
\]

We give the small-set estimate directly. Fix a set $U$ of size $u\le n/(4D)$ and suppose $n\ge4D^2$. Condition on the presence of any feasible collection of edges inside $U$. For any other potential edge $vw$ in $U$, its conditional probability of presence is at most $D^2/n$.

In a realization containing $vw$, fix the order of $v,w$. Choose an oriented edge $xy$ with both ends outside $U$ and with $vx,wy$ absent. Of at least $3n$ oriented edges, at most $2Du$ touch $U$ and at most $2D^2$ fail the nonadjacency tests. At least $n$ choices remain. Remove $vw,xy$ and insert $vx,wy$. This preserves simplicity, degrees and all required edges. Each realization without $vw$ has at most $D^2$ reverse choices, since $x,y$ must now be neighbors of $v,w$ respectively. Counting switches proves the conditional bound.

Put $r=6/5$ and $j=\lceil ru\rceil$. Choose $\eps>0$ so small that
\[
 \eps\le1/(4D),\qquad 3D^2\eps\le1,\qquad
 3(3D^2)^r\eps^{r-1}\le1/2.
\]
For $u\le\eps n$ the probability of some such set with $j$ or more edges is at most
\[
 \binom nu\binom{\binom u2}{j}(D^2/n)^j
 \le (3n/u)^u(3D^2u/n)^j
 \le [3(3D^2)^r(u/n)^{r-1}]^u.
\]
Here we expose each specified list of edges successively, with probability zero for an impossible prefix. We use $\binom ab\le(\e a/b)^b$ when $1\le b\le a$ and the zero convention for $b>a$. The sum up to $\sqrt n$ tends to zero by comparison with a geometric series of ratio $3(3D^2)^r n^{-(r-1)/2}$. The rest is bounded by the tail of $\sum_u2^{-u}$. This proves the claimed uniformity.
\end{proof}

A minimal fort induces a connected subgraph of the square of $G$, which joins distinct vertices at distance at most two. Indeed, each component of that induced subgraph is a fort by itself. Other vertices of the fort cannot be adjacent to it, and an outside vertex touching it cannot see another component. In particular $G[N[F]]$ is connected for minimal $F$.

\begin{corollary}\label{cor:cubic}
Any cubic counterexample to $3m\ge n$ contains a connected induced subgraph with at least $6/5$ times as many edges as vertices and order strictly less than
\[
 \frac{15\log(n/3)}{2\log(729/349)}.
\]
\end{corollary}
\begin{proof}
Take the closed neighborhood of a smallest fort. Combine \eqref{eq:degree} and \eqref{eq:density} with $|N[F]|\le5|F|/2$.
\end{proof}

\section{Separated winning sets}

\begin{theorem}\label{th:separated}
If $S_1,S_2$ are winning sets in a connected graph and the minimum distance between them is $\rho$, then $m\ge(3/2)^{\lfloor \rho/3\rfloor}$.
\end{theorem}
\begin{proof}
Let $L_j$ be the layer at distance $j$ from $S_1$. Use the blocks $(L_i,L_{i+1})$ for $i=1,4,7,\ldots$ with $i+2\le \rho$. In each block choose uniformly and independently among the following three options, counting choices with multiplicity. The first is the set of vertices in $L_i$ having a neighbor in $L_{i+1}$. The other two are the two color classes obtained as follows. On the graph induced by vertices of $L_{i+1}$ of degree at least two in $G$, two-color a spanning tree of each component, assigning isolated vertices either color. Only tree edges require opposite colors.

Each vertex in the first option has a neighbor one layer closer to $S_1$ and another one layer farther away. Each chosen colored vertex has an inward neighbor and either a neighbor of the other color or, if isolated in the coloring graph, another neighbor outside the layer. Indeed a vertex of degree one at positive distance can only have its single neighbor in the previous layer. Thus every selected vertex has two neighbors outside its choice. Different blocks have no edges between them, so the union is proper and stalled.

Each minimal fort $F$ meets both winning sets. Along a path in the square induced by $F$ between these hits, take the first step crossing from layers at most $i+1$ to layers at least $i+2$. Its lower endpoint is in layer $i$ or $i+1$. In layer $i$ it has an outward neighbor and belongs to the first option. In layer $i+1$ it must have degree at least two, since a leaf's neighbor lies in layer $i$ and cannot reach layer $i+2$ in one more edge. It therefore belongs to one of the color choices. Every block hits $F$ with probability at least $1/3$. Apply \eqref{eq:basic} to the $\lfloor \rho/3\rfloor$ independent blocks.
\end{proof}

For example, take $t$ layers of $s$ vertices with arbitrary edges inside layers, a perfect matching between each consecutive pair and no further edges. The end layers win by successive matchings. Each connected component meets every layer and has the restricted end layers as winning sets at distance $t-1$. Apply the theorem in each component and sum, since every minimal fort lies in one component. Thus the conjecture holds whenever $st\le 3(3/2)^{\lfloor(t-1)/3\rfloor}$.

\section{Remaining questions}\label{sec:questions}
We have not resolved the conjecture for all graphs. Even among vertex-transitive graphs, our proof leaves degrees three through six untreated in general. By Theorem~\ref{th:tw}, a counterexample contains a $K_4$ minor, and by Theorem~\ref{th:w4} it contains a $W_4$ minor. No linear bound $n\le Cm$ for all graphs is known to us. By Corollary~\ref{fifteen}, the first open case is $m=5$ with at least sixteen vertices. The method of Section~\ref{secfour} applies in principle to every fixed $m$, but the number of states grows quickly, and we do not have an argument that works for all $m$. The path reduction eliminates arbitrarily long runs of degree-two vertices from a smallest counterexample. Runs of exactly two are restricted by Corollary~\ref{cor:double}, but not excluded. Even in cubic graphs, the local lemma argument guarantees a concentration of minimal forts near one vertex. Its conversion to a linear lower bound uses the orbit of that vertex. The same holds for Theorem~\ref{th:orbit2}. The random graph estimate leaves exceptional graphs untreated.

The sharp versions of the following statements would each imply $3m\ge n$. We have tested them by computer, but these tests are not used in any proof.

\begin{enumerate}[label=(Q\arabic*)]
\item\label{q1} \emph{Does $n\le Z+2\lambda$ hold for every graph?} The forest bound suggests this. By Theorem~\ref{th:lamcore} it suffices to show $n\le Z+2\lambda-2$ for cores. All cores with at most ten vertices satisfy the latter inequality, by an exhaustive computer check. So (Q1) holds for all graphs with at most ten vertices. The same check shows that no core (as an ordinary graph) with eight, nine or ten vertices has $m\le3$.
\item\label{q2} \emph{Is $n\le3\lambda$, or at least $n\le C\lambda$ for a constant $C$?} The first inequality follows from (Q1), since $Z\le\lambda$. By Proposition~\ref{prop:ring} the constant 3 would be best possible. A linear bound with any constant would improve Theorem~\ref{th:rank}. By Lemma~\ref{lem:trans} it means that the classes $N_i$ have bounded average size.
\item\label{q3} \emph{Does every graph have at least $2^{n/3}$ different unions of minimal forts, including the empty one?} There are at most $2^m$ such unions. This holds for all connected graphs with three to nine vertices.
\item\label{q4} \emph{Does every core have one or two vertices whose deletion lowers $m$?} By Proposition~\ref{small} this would settle the conjecture. It holds for all 2-connected graphs with three to ten vertices. By Section~\ref{sec:obst} one vertex is not always enough.
\end{enumerate}
For (Q1), induction by deletion is a natural attempt. It is not enough to find a vertex $v$ with $s(G)\ge s(G-v)$. Theorem~\ref{th:lamcore} needs $s\ge2$ for cores, and $s(G-v)$ can be smaller than 2. For example, deleting a vertex of the core $C_{2k}$ gives a path, and $s=0$ for a path with $2k-1$ vertices. (We have $s\ge0$ by Theorem~\ref{th:forest}, and $\lambda\le k-1$ as in the upper bound for cycles in Section~\ref{sec:reduction}.) The following statement is sufficient.
\begin{proposition}\label{prop:drop} Suppose that every core $X$ has a nonempty set $S$ of vertices with $s(X-S)\le s(X)-2$. Then $n\le Z+2\lambda$ for all graphs.\end{proposition}
\begin{proof} Use induction on $n$. All proper induced subgraphs of $G$ have $s\ge0$. For an induced core $X$ of $G$ this gives $s(X)\ge s(X-S)+2\ge2$, where $X-S$ may be empty, with $s=0$. By Theorem~\ref{th:lamcore}, $s(G)\ge0$.\end{proof}
Conversely, if all cores have $s\ge2$, one can take $S=V(X)$. The point is that small sets seem to suffice. All 2-connected graphs with three to nine vertices have such a set with at most three vertices, and one or two are enough except for one graph with six and one with eight vertices. For both graphs in Section~\ref{sec:obst} two vertices are enough.

For (Q3), even a weaker bound would be useful, because of the following observation.
\begin{lemma}\label{lem:unions} The number of unions of minimal forts is at most $\sum_{k\le\lambda}\binom nk$.\end{lemma}
\begin{proof} Let $U$ be a union of minimal forts. Choose $e_1,e_2,\ldots$ outside $U$ greedily, such that $e_i$ lies in a minimal fort avoiding $e_1,\ldots,e_{i-1}$. This stops after at most $\lambda$ steps with a set $E$. Then every minimal fort avoiding $E$ lies in $U$. The minimal forts inside $U$ avoid $E$. So $U$ is the union of the minimal forts avoiding $E$, and is determined by $E$.\end{proof}
Hence if every graph has at least $2^{cn}$ unions of minimal forts for a fixed $c>0$, then $n\le C\lambda$ for a constant $C$ depending on $c$.

An annealing search over connected graphs with 16 to 20 vertices and a rotational symmetry found no graph with $n>3m$. The smallest value of $3m-n$ was 0, at 18 vertices. A second search over connected graphs with a cyclic symmetry and 12 to 36 vertices also found none.

\subsection*{An inequality with test vertices}
The following inequality is adapted to induction. Let some vertices of $G$ be blue and the others white, and apply the forcing rule until nothing changes. Let $W$ be the set of white vertices, $p$ the number of blue vertices with a neighbor in $W$, $a$ the number of minimal forts contained in $W$, and $T_W$ their union.
\begin{enumerate}[resume*]
\item\label{q5} \emph{Is $|T_W|\le3(a+p)$ always true?}
\end{enumerate}
For $p=0$ the inequality says that at most $3m$ vertices lie in minimal forts, which follows from $n\le3m$. Conversely, it would imply $n\le6m$ by Corollary~\ref{cor:size}. Any constant in place of 3 would give a linear bound. For $a=1$ it holds, since the proof of Proposition~\ref{prop:size} gives $|T_W|\le3p+2$. A search with at most 15 white vertices found no violation, but it is weak for more than about 12 vertices. The largest value found for $p\ge1$ was $3(a+p)-1$. The inequality is false with $|W|$ in place of $|T_W|$.
\begin{proposition}\label{prop:test} Consider a counterexample to $|T_W|\le3(a+p)$ with $|W|$ minimal. For $v\in T_W$ let $t_v$ be the number of minimal forts in $W$ that contain $v$, and let $d_v$ be the number of vertices $u\ne v$ in $T_W$ such that every minimal fort in $W$ through $u$ contains $v$. Then $d_v\ge3(t_v-1)$.\end{proposition}
\begin{proof} Color $v$ blue and force again. The minimal forts in $W$ without $v$ stay white. So in the new situation $a'=a-t_v$ and $|T'|=|T_W|-1-d_v$. Each force makes one blue vertex inactive and creates at most one new active blue vertex, so $p'\le p+1$. By minimality, $|T_W|-1-d_v\le3(a-t_v+p+1)$. With $|T_W|\ge3(a+p)+1$ we get $d_v\ge3t_v-3$.\end{proof}

\begin{proposition}\label{prop:zonepair}
Suppose $a=2$, with minimal forts $F$ and $H$ in $W$. Mark the two white neighbors of every blue vertex with exactly two white neighbors. If both $F\setminus H$ and $H\setminus F$ contain an unmarked vertex of degree at least two in $G[W]$, then $|T_W|\le 3p+6$.
\end{proposition}
\begin{proof}
Let $s$ blue vertices make the marks and let $r$ have exactly three white neighbors. Denote the sets of unmarked vertices of degree at least two in the respective differences by $X,Y$, of sizes $x,y$. There is no such vertex in $F\cap H$, since coloring it alone would win without permitting any first move. For any $i\in X$, $j\in Y$, coloring both wins. A first move must therefore arise from either
\begin{enumerate}[label=(\roman*)]
\item an edge $ij$ with at least one endpoint of degree two in $G[W]$, or
\item a blue vertex with exactly three white neighbors including $i,j$.
\end{enumerate}
In (ii) the third neighbor lies in $F\cap H$ by the two fort tests. Each such blue vertex accounts for at most one pair.

Choose one seed in each of $X,Y$ and complete forcing. At most $p-s$ unmarked vertices are forced by old blue vertices. Any vertex of degree at most one in $G[W]$ forced from within $W$ ends its forcing chain. There are at most $p+2$ such chains, including the two starting at our seeds. With at most $2s$ marked vertices, this gives
\[
 |T_W|\le 2p+s+2+x+y.
\]
It thus suffices to show $x+y\le r+4$, or to save the excess in this count.

Suppose first $x,y\ge3$. At most $2x+2y-5$ pairs can satisfy (i). If one side consists wholly of degree-two vertices, count the edges from that side. If at least three vertices in total have larger degree, count two per degree-two vertex. Otherwise each side has exactly one vertex of larger degree. Attaining $2x+2y-4$ would require every degree-two vertex to use two edges to the opposite side and no edge between two degree-two vertices, which is impossible. Hence $r\ge xy-2x-2y+5\ge x+y-4$.

Otherwise assume $1\le y\le2$ by symmetry. If some $j\in Y$ has degree two, (i) and (ii) give $x\le 2+r$. If not, choose $j\in Y$ as the second seed. Apart from at most $r$ exceptions every vertex of $X$ has degree two and is adjacent to $j$. When forced from within $W$ by a vertex other than $j$, such a vertex also ends its chain, since both its neighbors are then blue. At most one is forced by $j$ and one is the first seed. We can therefore replace $x$ in the displayed bound by $r+2$, using the same joint budgets for old sources and chain ends. This proves the claim.
\end{proof}
If both sets $X,Y$ are empty, the same count with arbitrary seeds in the two differences gives $|T_W|\le 2p+s+4$, allowing two extra vertices for the seeds. Thus a counterexample with two forts would require exactly one of $X,Y$ to be empty.

\section*{Verification and reproducibility}
\addcontentsline{toc}{section}{Verification and reproducibility}
\noindent The accompanying research software, \emph{Minimal Forts: Lean Formalization and Computational Certificates}, contains the Lean sources and verification logs, the finite certificates and programs for Sections~\ref{sec:tw} and~\ref{sec:w4}, and small checks for Theorem~\ref{th:seven} and Proposition~\ref{prop:zonepair}.
\newcommand{\softwareaddress}{\url{https://doi.org/10.5281/zenodo.25717889}}
It is available at \softwareaddress. The computer-assisted Theorems~\ref{four}, \ref{th:tw} and~\ref{th:w4} can be rechecked with it.
\subsection*{Formal verification}
A separate Lean 4.19.0 formalization covers Lemma~\ref{lem:weight} to Proposition~\ref{prop:size}, Theorem~\ref{th:rank}, Theorem~\ref{th:del} and Corollary~\ref{cor:deletion}, Proposition~\ref{pr:degree2}, Theorem~\ref{th:path} and Corollaries~\ref{cor:end} and~\ref{cor:path}. It also covers Theorem~\ref{th:product}, estimates \eqref{eq:basic}--\eqref{eq:regions}, both bounds of Proposition~\ref{prop:girth}, the density conclusion of~\eqref{eq:density}, Corollary~\ref{cor:cubic} and Theorem~\ref{th:separated}. Some bounds are given in equivalent multiplicative forms. The comparison with Mathlib and several probabilistic bounds require the optional Mathlib build. The full forest induction, the cut vertex formula, Theorems~\ref{th:orbit} and~\ref{th:random}, and the examples of these sections remain outside this verification.

An extension of this formalization covers Sections~\ref{sec:cores}--\ref{secfour} and~\ref{sec:obst}, in the form in which the results are used. For Lemma~\ref{glue}(i) this means the lower bounds for $m(G)$ in Lemma~\ref{step}. Except for the finite check in Lemma~\ref{check}, everything there is verified by the Lean kernel. This includes the proof that the finite check implies Theorem~\ref{four} and Corollary~\ref{fifteen}. The kernel replay covers 2\,438 declarations and reaches only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The finite check is too large for the kernel. It is evaluated by compiled code (\texttt{native\_decide}). So Theorem~\ref{four} and Corollary~\ref{fifteen} also depend on the axiom \texttt{Lean.ofReduceBool}, which expresses trust in the Lean compiler.

Theorem~\ref{th:tw} is formalized completely, for every finite graph, with the definition of a $K_4$ minor by four disjoint connected sets that are pairwise joined by edges. This includes Dirac's theorem, the construction by gluing, the theory of types, the induction, and the proof that the executable check implies all finite conditions. The check itself is again evaluated by compiled code. So Theorem~\ref{th:tw} depends on the three axioms above and on \texttt{Lean.ofReduceBool}. The kernel replay for everything except the evaluation of the check covers $2\,086$ declarations and reaches only the three standard axioms. The formal proof follows the simpler certificate at the end of Section~\ref{sec:tw}. The certificate of Lemma~\ref{twcheck} is not part of it. No other formalized result depends on \texttt{Lean.ofReduceBool}. Lemma~\ref{lem:trans}, Proposition~\ref{prop:ring}, Lemma~\ref{lem:unions}, Theorem~\ref{th:double}, Corollary~\ref{cor:double}, Proposition~\ref{prop:drop}, the values for even cycles in Section~\ref{sec:reduction} and the graph with twelve vertices in Section~\ref{sec:obst} are not formalized. A further extension covers Lemma~\ref{lem:glue}, Theorem~\ref{th:repl}, Theorem~\ref{th:local} and Corollary~\ref{cor:vt}, for integers $c$ in Theorem~\ref{th:repl}. It also proves $5n<39m$ for nonempty vertex-transitive graphs of degree at least three. These proofs use only the three standard axioms, and the kernel replay covers $1\,336$ declarations. Lemma~\ref{lem:choice} is formalized for regular graphs and uniform distributions, with rational constants. Theorem~\ref{th:w4}, Theorem~\ref{th:decide}, Lemma~\ref{lem:forest}, Corollary~\ref{cor:cw}, Theorems~\ref{th:dense}, \ref{th:orbit2} and~\ref{th:haxell} and Proposition~\ref{prop:test} are not formalized. Theorem~\ref{th:seven} and Proposition~\ref{prop:zonepair} are written proofs outside the Lean formalization. The elementary numerical checks for these proofs do not certify the arguments. The following identifiers have the prefix \texttt{Forts}.
{\small
\begin{longtable}{@{}ll@{}}
\toprule Result & Lean declarations \\ \midrule
\endfirsthead
\toprule Result & Lean declarations (continued) \\ \midrule
\endhead
Theorem \ref{core} & \texttt{Graph.reduction\_m}, \texttt{HG.reduction}, \texttt{Graph.smallest\_core}\\
Theorem \ref{disjoint} & \texttt{Graph.disjoint\_forts}, \texttt{HG.disjoint\_forts}\\
Theorem \ref{few} & \texttt{Graph.core\_three}, \texttt{HG.core\_three}\\
Corollary \ref{twelve} & \texttt{Graph.smallest\_thirteen}, \texttt{Graph.twelve}, \texttt{HG.twelve}\\
Lemma \ref{vis} & \texttt{HG.unspoiled\_visible}\\
Lemma \ref{local} & \texttt{HG.lone\_lt}, \texttt{HG.leaf\_lt}, \texttt{HG.contract\_le},\\
 & \texttt{HG.contract\_lt}, \texttt{HG.Bridge.count\_le}\\
Lemma \ref{step} & \texttt{HG.Cut.count\_step}\\
Proposition \ref{small} & \texttt{Graph.smallest\_deletions}, \texttt{Graph.smallest\_spoiled}\\
Theorem \ref{th:lamcore} & \texttt{Graph.reduction}, \texttt{Graph.reduction\_count}\\
Lemma \ref{two} & \texttt{HG.one\_fort}, \texttt{HG.two\_forts}\\
Lemma \ref{hub}, Prop.\ \ref{leaf} & \texttt{HG.WFew.hub}, \texttt{HG.Tri3.leaf}\\
Theorem \ref{four} & \texttt{HG.four\_minimal\_forts}, \texttt{HG.four\_forts} (given the check)\\
Corollary \ref{fifteen} & \texttt{Graph.smallest\_sixteen}, \texttt{Graph.fifteen\_vertices},\\
 & \texttt{HG.fifteen\_vertices}\\
Lemma \ref{check} & \texttt{Auto.case1\_true}, \dots, \texttt{Auto.case5\_true}\\
Theorem \ref{th:tw} & \texttt{no\_k4\_minor}, \texttt{elim\_three}, \texttt{Graph.dirac},\\
 & \texttt{tw2\_of\_check} (given the check)\\
Lemma \ref{lem:glue} & \texttt{Sep.count\_sum}\\
Theorem \ref{th:repl} & \texttt{Sep.replacement}\\
Theorem \ref{th:local} & \texttt{Sep.local\_change}\\
Corollary \ref{cor:vt} & \texttt{Trv.transitive\_eight} \\
$5n<39m$ for $d\ge3$ (transitive) & \texttt{Trv.transitive\_three}\\
Proposition \ref{astra} & \texttt{Ten.core}, \texttt{Ten.spoilers\_win}, \texttt{Ten.no\_deletion}\\
\bottomrule
\end{longtable}}

\subsection*{Use of artificial intelligence}
The author directed the project. OpenAI ChatGPT and Codex, Anthropic Claude and Google Gemini contributed substantially to the mathematical arguments, exposition, formal proofs, programs and automated reviews. ChatGPT and Codex developed the initial visibility and sampling arguments and the core Lean formalization. Claude contributed the covering, deletion, forest and cut-vertex arguments, the reductions and certificates in Sections~\ref{sec:cores}--\ref{sec:repl}, the first six results of Section~\ref{sec:trans} and substantial Lean code. Gemini supplied the consecutive degree-two reduction and a lower bound for cycles. OpenAI models found the examples in Section~\ref{sec:obst}, reviewed the two minor-exclusion certificates, identified gaps in earlier versions and contributed repairs. The gaps in Section~\ref{sec:w4} were repaired separately by Claude and by the OpenAI models. OpenAI models also contributed the degree-seven argument and the two-fort analysis in Section~\ref{sec:questions}. The automated reviews shared some implementations, as detailed above.

\end{document}